\documentclass[11pt]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[T1]{fontenc}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\usepackage{fancyhdr}
\title{
$C^\infty$-Kolmogorov typicality of diffeomorphisms exhibiting infinitely many sinks}
\author{Text generated by Pierre Berger}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We extend the argument of Berger and Biebler for surface maps to
diffeomorphisms in every dimension at least three. For each
$2\le r\le\infty$ we construct a nonempty open set of diffeomorphisms
such that, in a generic $C^r$ family with values in this set, almost
every parameter exhibits infinitely many sinks accumulating on a
horseshoe. In the $C^\infty$ setting this disproves conjectures of
Palis and of Pugh and Shub on typical dynamics. We adapt Berger's
parablenders to match unstable curves to the stable disc of an
index-two saddle. We obtain this matching at successive orders in
the parameter by the renormalization of Berger and Biebler. For each
$n\ge1$ we also obtain a dense set of smooth families exhibiting $n$
persistent quadratic homoclinic tangencies on distinct orbits at
almost every parameter.
\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:scope}
A dynamical property is \emph{Kolmogorov typical} in an open set if,
for a generic family with values in that set, it holds at Lebesgue
almost every parameter. Berger and Biebler proved that the coexistence
of infinitely many sinks is Kolmogorov typical in a nonempty open
set of smooth maps of any surface \cite[Theorem~A]{BB}. For
$2\le r<\infty$ they proved the corresponding result for $C^r$
diffeomorphisms in dimension at least three \cite[Theorem~C]{BB}.

Here we carry out the higher-dimensional extension of the surface
construction suggested in \cite[\S1]{BB}. This gives a common proof
for $C^\infty$ diffeomorphisms and for every finite integer order
$r\ge2$. The open set of diffeomorphisms is chosen before the
parameter manifold, and genericity is taken in the full space of
families with values in that open set.

\begin{theorem}\label{th:target}
For $r\in\{2,3,\ldots,\infty\}$ and any smooth manifold $M$ of
dimension $m\ge3$ there exists a nonempty open set
$\mathcal U^r\subset\operatorname{Diff}^r(M)$ such that for every
compact smooth parameter manifold $P$, a residual set of families
$F=(f_p)_{p\in P}$ with values in $\mathcal U^r$ has the following
property. For almost every $p$, there exist a nontrivial horseshoe
$K(f_p)$ and distinct attracting periodic orbits $O_j$ of $f_p$ with
\[
 e(K(f_p),O_j):=\max_{x\in K(f_p)} d(x,O_j)\longrightarrow0.
\]
For finite $r$ the parameters with infinitely many sinks have dense
interior.
\end{theorem}

\subsection*{Two conjectures on typical dynamics}
For closed $M$ of dimension at least three, the smooth case of
Theorem~\ref{th:target} disproves two conjectures formulated in the
1990s. Palis \cite[Conjecture~IV]{Pa00} predicted, in particular,
that in a generic $k$-parameter family the parameters with infinitely
many sinks form a null set. Take $P=\mathbb T^k$, $k\ge1$. Families
with values in $\mathcal U^\infty$ form a nonempty open subset of
the space of smooth families. Any residual set in the latter space
meets the residual set of Theorem~\ref{th:target}, where the
parameters with infinitely many sinks have full measure.

Pugh and Shub \cite[Conjecture~3]{PS95} predicted that for almost
every diffeomorphism in a generic finite-dimensional submanifold
of the space of diffeomorphisms, each chain recurrence class is
open in the chain recurrent set. To see the contradiction directly,
fix a periodic point $x$ of the horseshoe $K(f_p)$. The excess
estimate in Theorem~\ref{th:target} gives points $x_j\in O_j$ with
$x_j\to x$. Each sink is a chain recurrence class of its own,
since sufficiently small pseudo-orbits starting on it cannot leave
an arbitrarily small trapping neighborhood. Thus the class of $x$
is approached by other classes and is not relatively open.

To apply the theorem to submanifolds, observe that smooth embeddings
$P\hookrightarrow\mathcal U^\infty$ contain a nonempty open set
in our family space. Indeed, take
an embedding $i:P\hookrightarrow\mathbb R^N$ and postcompose a
fixed $f\in\mathcal U^\infty$ with small translations of sizes
$\delta i_j(p)$ in $N$ disjoint coordinate balls, cut off away
from their centers. Evaluation at the $f$-preimages of the centers,
in the translation coordinates, recovers $\delta i(p)$. This
evaluation remains an embedding for nearby families by compactness.
For compact $M,P$ the joint smooth topology is the smooth topology
on parametrizations. The projection from embeddings to their images
with the quotient topology is open, since the saturation of an open
set is a union of its reparametrizations. Hence a residual assertion
for the images pulls back to a residual assertion for embeddings,
and reparametrization preserves the smooth measure class. This gives
the stated contradiction also in that formulation.

Earlier counterexamples at finite regularity were obtained by
Berger \cite{Be16,Be17}. Here the counterexamples hold in the
$C^\infty$ topology, on the same open set of maps for every
parameter dimension.

\subsection*{Persistent tangencies}
We also obtain the diffeomorphism counterpart of
\cite[Theorem~B]{BB}.
For an index-one saddle a quadratic homoclinic tangency means
contact of order exactly two between its unstable curve and its
stable hypersurface at a point other than the saddle. Equivalently,
a local defining function of the stable sheet has a double zero
with nonzero second derivative on a regular parametrization of the
unstable arc. Persistence below is along the given family.

\begin{theorem}[Persistent quadratic homoclinic tangencies]\label{th:tangencies}
Use the same $M$, $\mathcal U^\infty$ and $P$ as in
Theorem~\ref{th:target}. For every integer $n\ge1$ there is a
$C^\infty$-dense set of smooth families with values in
$\mathcal U^\infty$ having the following property.
On an open subset of $P$ of full measure the continued, sectionally
dissipative saddle fixed point $Q_*(f_p)$ of unstable dimension one
has at least $n$ quadratic homoclinic tangencies on distinct orbits.
More precisely, about each parameter in that set there is a common
parameter neighborhood on which the $n$ tangency points vary smoothly
and the contacts remain quadratic on pairwise different orbits.
In particular the map is a local diffeomorphism near the closure
of each of these orbits, as it is globally invertible with smooth inverse.
\end{theorem}

\begin{remark}[Common neighborhood and exterior connections]\label{rem:common}
As in \cite[Remark~1.2]{BB}, one may take a single nonempty open
$\mathcal U^2\subset\operatorname{Diff}^2(M)$ and
\[
 \mathcal U^r=\mathcal U^2\cap\operatorname{Diff}^r(M),
 \qquad r=2,3,\ldots,\infty .
\]
Here every map is globally invertible, regardless of the Euler
characteristic. The index-one fixed point $Q_*$ continues throughout
$\mathcal U^2$ and contracts every two-dimensional area at the
fixed point in the model metric. The configuration fits inside a
closed coordinate ball. One can connect $Q_*$ in both directions
to exterior hyperbolic sets by changing the map away from the
prescribed branches. Proposition~\ref{prop:surgery} gives the precise
access and dimension conditions, including transverse connections
to exterior index-one saddles and horseshoes.
\end{remark}

\subsection*{The role of parablenders}
Our local configuration is similar to those of Berger
\cite[\S4]{Be16} and \cite[\S2.3, Example~2.7]{Be17}.
Berger introduced \emph{parablenders} in \cite[\S2]{Be16} to
produce robust \emph{paratangencies}. Fix a finite order $k$.
For an open set of families of test curves and at each nearby
parameter $p_0$, the parablender supplies a local unstable curve
quadratically tangent to the test curve at $p_0$. As the curves
vary with $p$, the critical value of the difference of their local
graph functions has zero $k$-jet at $p_0$. This choice of unstable
curve remains possible under perturbation. At a dissipative
homoclinic tangency, Berger used this flatness to create sinks
throughout a parameter neighborhood by a single perturbation
\cite[\S3]{Be16}.
Berger, Crovisier and Pujals \cite{BCP17} formulated the covering
property behind this construction in terms of the induced action
on jets.

\subsection*{Relation to the proof of Berger and Biebler}
In \cite{Be16,Be17} one starts with an open set of families
exhibiting a parablender of a given order. Berger and Biebler
\cite{BB} start with an open set of maps. For each finite order,
they obtain parablenders of that order by renormalization at
almost every parameter of an arbitrarily small perturbation of
the family.
We follow their proofs of Theorems~A and~B closely, in particular
their induction on the order of parameter jets
\cite[Theorems~4.3, 6.1 and~7.1, and \S8]{BB}. Starting with two
collections of branches with the same covering property, one
prescribes the last symbols of long words so that their endpoints
can be moved independently. At order $k$, the previous step supplies
histories whose central heights vanish through order $k-1$.
After rescaling, the new displacements give a covering in the space
of $k$-jets for a positive proportion of the auxiliary parameters
at arbitrarily small scales. As in \cite{BB}, the Lebesgue density
theorem and Fubini's theorem turn this estimate into an
almost-everywhere statement. The passage from finite orders to
smooth families and the construction of persistent tangencies on
successive parameter domains follow \cite[\S4.1, Lemma~4.7 and
Proposition~4.10]{BB}.

The main geometric change is that the expanding branch of the
surface construction becomes an index-two saddle. Its stable disc
takes the place of the source whose jet is covered by the
parablender in \cite[hypothesis~$(H_3)$]{Be17}.
We pull back discs across the additional contracting directions,
using the geometry of Li and Turaev \cite[\S2]{LT}. The central
multiplier close to $-1$ in \cite[\S5]{BB} is obtained here for
the return itself by adding a bounded prefix to a hyperbolic word.
At finite regularity, Section~\ref{fin:promotion} uses nested returns
to control the last parameter derivative on a fixed cube.

\subsection*{Conventions and topology}
We use second countable Hausdorff manifolds, with nonempty phase space
of fixed dimension. A boundary of $M$ is harmless since all
constructions take place in an interior ball. Parameter boundaries
and corners are allowed, with derivatives up to the boundary in
charts. We use integer orders as in \cite{BB}, without claims about
noninteger H\"older spaces. Take a compatible metric on $M$, for instance Riemannian distance
truncated at one on each component and distance two between components. The excess condition in Theorem~\ref{th:target} means each point of the
horseshoe is approximated by points of every sufficiently late orbit,
uniformly. Orbits may also visit regions far from the horseshoe.
Use any smooth positive probability density on nonempty $P$ (positive
weights in dimension zero). Empty $P$ is immediate.

Use the subspace topology of joint compact-open $C^r(P\times M,M)$
as in \cite[\S4.1, before Lemma~4.7]{BB}. Smooth neighborhoods
on a compact support test only finitely many derivatives. We record
some topology details for noncompact $M$. The joint mapping space is
completely metrizable and second countable. For instance embed $M$
properly as a closed smooth submanifold of Euclidean space (with
boundary when applicable), and use uniform convergence of derivatives
in a countable compact exhaustion in charts. Compatibility of the
limiting derivatives follows by integration on coordinate segments.
The conditions that $(p,x)\mapsto(p,f_p(x))$ be one-to-one and have
invertible spatial differential are countable intersections of open
conditions by compact exhaustion of the distinct pairs and of the
domain. Impose also preservation of boundary and interior (closed
and countably many open conditions respectively). In this subspace,
covering $P\times L$ by the image for each compact exhaustion member
$L\subset M$ is open. Indeed local inverse neighborhoods cover this
compact set, and smaller such neighborhoods persist by the inverse
function theorem with parameters, in half-space charts using boundary
preservation if necessary. Thus surjectivity is another $G_\delta$
condition. The resulting space is Baire. The condition $f_p\in
\mathcal U^r$ for all $p$ is open by compactness of $P$ and continuity
of evaluation into the map space.

We require closeness to a model only on finitely many compact subsets
of an interior coordinate ball, with images in the ball. Any given
finite-order family can first be made jointly smooth there, on
slightly smaller collars, by an arbitrarily small perturbation.
Indeed mollify its coordinate expressions locally on $P$ and in
space, using a finite partition of unity and a spatial cutoff.
For charts meeting corners use one-sided translated mollifiers
whose supports stay inside the parameter orthant. The approximations
converge in $C^r$ by uniform continuity of the derivatives.
A small compactly supported change stays diffeomorphic. Composing with
the old inverse gives a uniformly $C^1$-small change of the identity
supported inside the chart, hence invertible by the contraction
principle after extending the displacement by zero. No regularity
of the given family elsewhere beyond the original one is needed.
All subsequent changes can have compact support in these collars.

\begin{lemma}[Finite tests]\label{lem:tests}
Suppose a single nontrivial horseshoe varies continuously on the map
neighborhood in Hausdorff distance. For each $\xi>0$, suppose that
arbitrarily close to each family one can find a family with a
hyperbolic sink $O$ satisfying $e(K,O)<\xi$ at parameters of
measure $>1-\xi$. Then the almost-everywhere conclusion holds.
For the additional finite-order assertion, it suffices that in every
family neighborhood and for every nonempty open parameter set $V$
one can find a nonempty open family subneighborhood $\mathcal N$ and a
closed parameter cube $C\subset V$ with nonempty interior such that,
for each $\xi>0$, the same single-sink test is dense in $\mathcal N$
simultaneously on $C$.
\end{lemma}
\begin{proof}
The strict test is open in $(F,p)$ by hyperbolic continuation. The
large-measure test is open by keeping a compact subset of good
parameters of measure $>1-\xi$. Take the residual intersection for
$\xi=2^{-j}$. Summability gives eventual success at almost every
parameter. For any one finite orbit $e(K,O)>0$ since $K$ is infinite,
so a subsequence consists of distinct orbits. This also applies to
parameter atoms.

For the other test, openness on $C$ follows from compactness. Its
countable intersection over $j$ is residual in $\mathcal N$. For
each $V$ from a countable base take a maximal disjoint collection
of such open family subneighborhoods. It is countable by second
countability and its union is dense. The union of the local residual
sets is residual in the whole space, since a relatively nowhere dense
set in an open set is nowhere dense in the ambient space. Intersect
over $V$. At every parameter of each corresponding cube the same
subsequence argument works. This proves dense interior.
\end{proof}

All local parameter arguments below are on compact cubes inside charts
with room for cutoffs. An open cover of a full-measure subset by
successful patches can be reduced, at arbitrarily small measure cost,
to finitely many disjoint closed subcubes with disjoint slightly
larger open collars subordinate to that cover. To see this, first
take disjoint compact cores in a measurable partition subordinate to
a finite chart cover, discarding the null boundary. Separate the cores
by disjoint open chart neighborhoods. Inside each, use the maximal
dyadic cubes whose closures lie in one successful open patch, ignoring
the countable union of faces. Keep finitely many and shrink slightly.
In dimension zero use points. Smooth parameter cutoffs allow independent
perturbations there, arbitrarily small in any prescribed finite norm.
At each of finitely many stages the discarded measure can be taken
less than a prescribed fraction of a total error. Thus each finite
test requires only finitely many local perturbations. For
Theorem~\ref{th:tangencies} we take a smooth limit of such stages
while preserving the previously obtained contacts.

\subsection*{Strategy and order of choices}
There are two kinds of local branches in the main box. The four
original branches $H_i$ expand $x$ and contract $(y,z)$. Their
horseshoe is the set to be approximated. The branch $E$ expands
$(x,y)$ and contracts $z$. Its central multiplier $\mu$ is negative.
Throughout, index means unstable dimension, $z\in\mathbb R^{d_s}$
with $d_s=\dim M-2$, and $Z=[-1,1]^{d_s}$. Words are read in
chronological order. Later, $H$ can denote a new system of
index-one returns. Each return is a restriction of a specified
iterate in the original branches. Earlier visits to the rescaled
box are allowed. The fixed branch $E$ is used at every stage.
The roles of the sections are as follows.

\begin{enumerate}
\item Normalize the transverse derivative along the one stable
disc of $E$. The inverse passage has weak component
$\mu^{-n}(h_p+o(1))$ in every fixed smooth norm. The estimate
keeps $z$ at its original scale. For a contracting word $w$, use a
scalar $a_w$ comparable to its entire stable derivative. An even
prefix varies $\log|a_w|$ modulo $2\log|\mu|$. This gives returns
$E^n w$ with central slopes in a chosen interval just above $-1$.
\item At a prescribed parameter, inverse discs give a past
whose central height vanishes through a given jet order.
Independent changes at the very last visit give full rank in
the next homogeneous degree. Rectangular differentiation in the
lower coefficients then gives the desired new branches for almost
every parameter of a small perturbation. Their pairwise compositions
are close to translations by differences of affinely independent jets.
\item For finite $r$, strict order-$(r-1)$ covering survives in
the joint $C^r$ topology. To obtain small order-$r$ errors at
\emph{every} parameter of the same cube, we transport the top
residual tensor by a succession of affine operations
$B\mapsto A+t B$ with both signs of $t$ available. This step is
independent of the almost-everywhere increase of jet order.
\item From a second saddle $Q_*$ we visit the original horseshoe,
follow a long finite part of the selected past, spend time near $E$
and pass through a fold back to $Q_*$. Solving the value and critical
equations together gives the sink. Its cost in the required
family norm is controlled by the central height jet.
\end{enumerate}
The model and the rates for its neighborhood are in
Section~\ref{sec:model}. For the smooth conclusion one may skip
Section~\ref{fin:promotion}. The proof of the family statement in
Section~\ref{sec:end} specifies which density test is used in each
case. Section~\ref{sec:tangencies} obtains persistent contacts by using
the same fold without closing up the orbit. Section~\ref{sec:surgery}
proves Remark~\ref{rem:common}.

\section{Coupled crossing branches and powers of the index-two branch}
\label{box:section}

We follow the formalism of boxes and implicit representations of
Berger and Biebler \cite[Definitions~3.5 and~3.8, Propositions~3.9--3.12
and~3.23]{BB}. For the cross form, invariant cones and stable discs
we also follow Li and Turaev \cite[\S\S2.1--2.2]{LT}.
Our $(x,y,z)$ correspond to their $(y,x,z)$ in the center-stable
cross form with one fast unstable direction. We give the arguments
because the index-two branch has neither an open repulsion basin
nor a contracting full inverse.

\subsection{Charts, branches and faces}

Write $I=[-1,1]$, $Z=I^{d_s}$, $d_s=\dim M-2\geq1$, and $Q=I^2\times Z$.
Use maximum norms on blocks and products, and the associated operator
norms. Thus all row estimates below include the full sums over scalar
coordinates. In dimension three $z$ is scalar, and for $d_s>1$ it is a
vector throughout. Maps extend to open neighborhoods of the closed
sets on which they are used. A collar means a slightly enlarged box.
Estimates involving parameters are on compact coordinate patches with
extensions, including one-sided restrictions of such patches.

We consider finitely many local diffeomorphisms near the affine models
\begin{align}
 H_i(x,y,z)&=((x-a_i)/\kappa_i,\ b_i+c_i y,\ d_i+B_i z),
   \label{box:H}\\
 E(x,y,z)&=(\Lambda x,\mu y,B z).
   \label{box:E}
\end{align}
Here $0<|\kappa_i|<1$, $0<|c_i|<1$,
$\|B_i\|<|c_i|$, $1<|\mu|<|\Lambda|$, $\|B\|<1$, and all stable
matrices are invertible. We assume
\[
 |a_i|+|\kappa_i|<1,\qquad |b_i|+|c_i|<1,\qquad
 \|d_i\|+\|B_i\|<1.
\]
The strict margins, including gaps between rates, can be taken uniform
over the finite list. For actual disjoint branches require positive
separation of the input strips and of the image strips. For example
disjoint closed input $x$-intervals and disjoint closed output $z$-boxes
suffice, including the branch $E$. Separation is unnecessary for the
calculus of specified words. Section~\ref{sec:model} gives a simultaneous extension for the
specific disjoint list used in the proof.

For a splitting $(u,v)$ use the whole domain $Q_u\times Q_v$ of
\emph{mixed data} $(u_1,v_0)$ and the representation
\begin{equation}\label{box:cross}
 (u_0,v_1)=(A,C)(u_1,v_0),\qquad
 (A,C)(Q)\subset\operatorname{int} Q,\qquad
 \|D_{(u_1,v_0)}(A,C)\|\le q<1.
\end{equation}
For $H_i$ take $(u,v)=(x,(y,z))$, for $E$ take
$(u,v)=((x,y),z)$. More explicitly, we use
\[
 (x_0,y_1,z_1)=(X_H,Y_H,Z_H)(x_1,y_0,z_0),\qquad
 (x_0,y_0,z_1)=(X_E,Y_E,Z_E)(x_1,y_1,z_0).
\]
The mixed parametrization has two embeddings
$(u_1,v_0)\mapsto(A(u_1,v_0),v_0)$ and
$(u_1,v_0)\mapsto(u_1,C(u_1,v_0))$ onto the input and output blocks.
Input faces $v_0\in\partial Q_v$ lie on the incoming faces of the
ambient box. The remaining input faces correspond to
$u_1\in\partial Q_u$ and map to the outgoing faces. All other
coordinates of these two blocks, namely $u_0$ and $v_1$, have a
fixed positive distance from their respective outer faces. Corners
are understood using the parametrizations. For $E$ both $x_1$ and
$y_1$ are exit coordinates, while $z_0$ alone is incoming.

These assertions, with $q$ chosen between the maximum model cross
norm and one, hold for sufficiently small spatial $C^1$ perturbations
on collars of the model input blocks. Indeed solve for $u_0$ from
$F_u(u_0,v_0)=u_1$. Subtract the affine equation and apply the inverse
of its constant linear part. The resulting fixed point map is a
contraction on a uniform small closed ball about the model solution,
with image in its interior. Injectivity there and on a fixed convex
collar follows from the same derivative estimate. The equation for
$v_1$ then gives $C$. Both parametrizations are embeddings since the
first is an injective immersion by this construction and the second
is its composition with $F$. The implicit function theorem gives
joint $C^r$ regularity from joint $C^r$ data, also on a smaller
collar. By continuity we may keep half the minimum affine face
margin, and half the minimum separation when required. For later
use one can carry this out first on a fixed slightly larger cube,
since all inequalities are strict.

\subsection{Same-index words, coding and domination}

\begin{proposition}\label{box:same}
Any nonempty finite word in branches with a common splitting and
\eqref{box:cross} has a representation \eqref{box:cross} with the
same $q$ and face margin. Domains are the points following the
specified branches in order. If the branches vary jointly in $C^r$,
$1\le r\le\infty$, their finite-word cross maps have uniform
joint bounds of each available finite order, for a fixed family.
Future codes give stable graphs $u_0=U(v_0)$ and past codes give
unstable graphs $v_0=V(u_0)$, each of Lipschitz constant at most $q$
and jointly $C^r$ in its free variables and the parameters.
If inputs and outputs are pairwise disjoint, the bi-infinite codes
give a locally maximal hyperbolic set conjugate to the full shift
for the union of the branches, of unstable dimension $\dim u$.
\end{proposition}

\begin{proof}
For letters $F_0,\ldots,F_{n-1}$ in chronological order, prescribe
$(u_n,v_0)$. Update simultaneously
\[
 (u_j,v_{j+1})\longleftarrow
 (A_j,C_j)(u_{j+1},v_j),\qquad 0\le j<n.
\]
This is a contraction of the closed product in the supremum norm.
At its unique fixed point every updated coordinate is interior with
the given margin. For two boundary data sets whose distance is $b$,
the supremum $a$ of differences of updated variables satisfies
$a\le q\max(a,b)$, hence $a\le qb$. The initial point recovers the
whole orbit by iteration and the terminal point recovers it by
inversion along the word. In either parametrization a tangent vector
with zero image likewise gives the zero orbit variation. This proves
the embedding assertions, including the faces, for the composite.

Use the same equations in bounded sequence spaces on a half-line or
the full line, omitting boundary data at infinite ends. These maps on
an open neighborhood of the fixed point in the supremum norm are
jointly $C^r$. Indeed, the coordinatewise Taylor remainders are
uniform by compactness, finite alphabet and the collars. The inverse
of identity minus the derivative in updated variables has norm at
most $(1-q)^{-1}$ by the geometric series. The implicit function
theorem and differentiation, inductively on the order, now give the
claimed uniform bounds, independently of length. This argument also
gives continuity of the graphs in the code in each finite order.
For values, $N$ updates from a fixed initial guess use only $N$
nearby letters and approximate the fixed point with error $O(q^N)$.
For derivatives, use the same local approximation for the inverse
operator by finite geometric sums, and induction using continuity of
the finitely many coefficient functions on compact sets.

On the stable graph, the new $v_1$ changes by at most $q$ times
the change in $v_0$ by the same supremum estimate, and the iterated
estimate gives $q^n$. The unstable graph gives the reverse estimate
in backward time. At each bi-infinite orbit the two tangent graphs
are complementary since their slopes are bounded by $q$. They are
invariant and contract in the stated time directions. Each code has
one orbit and distinct codes yield distinct points by disjointness.
The correspondence is a homeomorphism by compactness and continuity.
The set lies in the interiors of the input blocks, since $v_0$ comes
from a previous output and $u_1$ from a next input. All full orbits
in the union of those interiors are coded. This gives local maximality
for the branch map.
\end{proof}

If branches are specified iterates of a single diffeomorphism,
coding of the underlying orbit may fail to be unique. For a finite
list of positive return times and a compact collection of full coded
orbits as above, the union of their orbit segments, including all
intermediate phases, is still hyperbolic. Indeed push the two tangent
spaces along each segment. Bounded times and compactness give uniform
bounds for the intermediate derivatives, their inverses and the
angles of the transported splittings. If the same point arises
several ways, its stable space consists precisely of the vectors with
bounded forward orbit under the derivative, and similarly for the
unstable space in backward time. This follows by the exponential
estimates on the splitting, so the two spaces are independent of
the coding. Continuity descends from the compact coded phase space.
This argument alone does not give a new locally maximal full shift
for those iterates.

Fix $0<\alpha<1$. In addition to the contracting cross equations we
will use
\begin{equation}\label{box:cones}
 \max(|dy|,\|dz\|)\le\alpha|dx|,
 \qquad \max(|dx|,|dy|)\le\alpha\|dz\|.
\end{equation}
The first cone maps strictly inside itself forward, with $|dx|$
expanded. The second does so backward, with $\|dz\|$ expanded.
Indeed at a diagonal model with rates $(L,c,D)$ in forward time,
$|L|>\max(1,|c|)$ and $\|D\|<\min(1,|c|)$.
The forward slope bound is multiplied by at most
$\max(|c|,\|D\|)/|L|$, the backward slope bound by at most
$\|D\|/\min(|L|,|c|)$. Expansion factors are at least $|L|$ and
$1/\|D\|$, respectively. Compactness of the unit cones and
continuity preserve strict inequalities with uniform gaps for
small perturbations. The same cone statements persist under all
compositions on their actual domains. For the index-specific
splitting of \eqref{box:cross}, $\|dv_0\|\le\|du_0\|$ implies
$\|du_0\|,\|dv_1\|\le q\|du_1\|$, directly by differentiating
the cross equation. The reverse cone statement follows by exchanging
input and output and the roles of the blocks.

\subsection{Mixed words}

\begin{proposition}\label{box:mixed}
Let $H$ and $E$ denote any same-index blocks of the respective types
above satisfying \eqref{box:cross} and \eqref{box:cones}. For
$H\circ E$, with times $0,1,2$, the free data $(x_2,y_1,z_0)$
run over the whole cube. The two functions giving $y_0$ and $y_2$
are strictly monotone with nonzero derivatives in $y_1$ at fixed
$(x_2,z_0)$. Hence for an incoming interval of $y_0$ strictly
bracketed by the two endpoint values one has a full representation
over $(x_2,y_0,z_0)$, restricted to that interval. One may similarly
use a bracketed outgoing interval of $y_2$.

For $E\circ H$ at fixed $(x_2,y_0,z_0)$ there is a scalar matching
equation in $y_2$ with nonvanishing derivative. Opposite strict
endpoint signs for all such data suffice for a full representation
over $(x_2,y_0,z_0)$.
\end{proposition}

\begin{proof}
For $H\circ E$ solve
\[
 x_1=X_H(x_2,y_1,z_1),\qquad z_1=Z_E(x_1,y_1,z_0).
\]
The right hand side is a contraction in $(x_1,z_1)$ with constant
$q$ (take the larger of the two constants). The other coordinates
follow by substitution, with the same regularity and uniform
derivative bounds as for ordinary words. If $dy_0=0$ for the variation
$dy_1=1$, the initial tangent vector has only an $x$ component, so
$dx_2=0$ is impossible by the first cone. If $dy_2=0$, the final
tangent vector has only a $z$ component, contradicting $dz_0=0$ by
the second cone. The vectors in question are nonzero since each
branch is a diffeomorphism and $dy_1=1$.

For $E\circ H$, fix also a trial $y_2$ and solve the contraction
\[
 x_1=X_E(x_2,y_2,z_1),\qquad z_1=Z_H(x_1,y_0,z_0).
\]
The scalar equation is
$G(y_2):=Y_E(x_2,y_2,z_1)-Y_H(x_1,y_0,z_0)=0$.
If $G'(y_2)=0$, varying $y_2$ at speed one gives matching tangent
data at the middle time. Even if the two base points have different
$y_1$ coordinates, the linear maps at these points obey the same
cones in the common chart. The pure $x$ input cannot give $dx_2=0$,
a contradiction. The intermediate value theorem and the implicit
function theorem prove both statements. All changes to mixed
coordinates preserve the embedding property by the orbit argument
in Proposition~\ref{box:same}.
\end{proof}

Neither nonempty intersection nor the existence of these coordinates
implies index-one hyperbolicity. One must still check the face and
derivative bounds after restriction and rescaling. For example, for
$E\circ H$, suppose that on a fixed chart the cross functions tend
in $C^k$, $k\ge1$, to
\[
 (X_H,Y_H,Z_H)=(0,b+c y_0,d_*),\qquad
 (X_E,Y_E,Z_E)=(\Lambda^{-1}x_2,\mu^{-1}y_2,Bz_1),
\]
with $\|d_*\|<1$. If $|\mu|(|b|+|c|)<1$, the strict signs persist,
and the composite cross functions tend to
$(0,\mu(b+c y_0),Bd_*)$. This follows by uniform inversion of the
matching system, since its limiting scalar derivative is
$\mu^{-1}\ne0$. Thus \eqref{box:cross} holds for sufficiently
close terms. More generally the same proof allows limiting $Z_E=S(z_1)$
with $\|DS\|<1$ and interior range. The limits can involve parameters
when all margins and derivative estimates are uniform. We will use the first order of composition, namely $E$ followed
by $H$, with explicit bounds in Section~\ref{rn:ren}.

\subsection{Powers in a fixed chart for the original index-two branch}

\begin{proposition}\label{box:powers}
Assume in addition to \eqref{box:E} that
\begin{equation}\label{box:gap}
 \|B\|\,|\Lambda|<|\mu|,\qquad \|B\|\,|\mu|<1.
\end{equation}
For $C^\infty$ families of sufficiently spatially $C^2$-small
perturbations of the affine branches, there exists a jointly smooth
change of chart on a collar of $Q$, spatially $C^1$ close to the
identity, in which the previous conclusions hold. Write
$u=(x,y)$, let $\Lambda_p,\mu_p$ be the two expanding eigenvalues
at the continued fixed point, ordered by decreasing modulus, and
$D_p=\operatorname{diag}(\Lambda_p,\mu_p)$.
The local unstable sheet is $z=0$, the stable disc is $u=0$,
and on the latter
\[
 E_p(0,z)=(0,S_p(z)),\qquad
 D_u(E_p)_u(0,z)=D_p,\qquad
 \sup\|D_z S_p\|<1.
\]
There is a smooth scalar $h_p(u)$ defined on the entire projected box,
spatially $C^1$ close to $y$, with $h_p(0)=0$ and $D_u h_p(0)=(0,1)$.
For the cross form of $E_p^m$ on the whole $(u_m,z_0)$ box, there are
$0<\theta,\rho<1$, with $\rho\sup_p |\mu_p|<1$, such that
\begin{equation}\label{box:asymptotic}
 \mu_p^m x_0=O_k(\theta^m),\qquad
 \mu_p^m y_0=h_p(u_m)+O_k(\theta^m),\qquad
 z_m=O_k(\rho^m).
\end{equation}
Here $O_k$ bounds the full $C^k$ norm in $(p,u_m,z_0)$ for each
finite $k$. The smallness threshold uses only spatial norms through
order two and the model margins. Constants at order $k$ may depend
on the smooth family and the order. The chart and the open spatial
condition are independent of $k$.
\end{proposition}

\begin{proof}
Work first on a slightly enlarged cube. By
Proposition~\ref{box:same} the stable and unstable graphs of the
fixed point are jointly smooth. They are spatially $C^2$ close to
their model planes, by the same contraction and the equations for
the first two derivatives. If $s(z)$ and $t(u)$ are their graph
functions in the original coordinates and $(u_*,z_*)$ is the fixed
point, use the chart into the original coordinates
\[
 (u,z)\longmapsto
 \big(u+s(z+z_*),\ z+t(u+u_*)\big).
\]
It fixes the origin at the fixed point and straightens both graphs.
It is an embedding on a smaller collar by its $C^1$ proximity to the
identity. A further linear change of $u$ close to the identity
diagonalizes the transverse derivative at the origin, smoothly
because the real eigenvalues are simple and separated. Use
$E$ for the resulting map and temporarily omit $p$. Set
$A(z)=D_u E_u(0,z)$, $A(0)=D$. The stable map $S(z)=E_z(0,z)$
has $S(0)=0$. Its image lies in the interior with a uniform margin.

To normalize the transverse derivative along this one disc define
\[
 P_n(z)=D^{-n}A(S^{n-1}z)\cdots A(Sz)A(z),\quad P_0=\mathrm{Id}.
\]
Choose constants $\sigma,L,\ell$ with
$\sup\|DS\|<\sigma<1$, $\sup\|A\|<L$,
$1<\ell<\inf_p|\mu_p|$ and $\sigma L/\ell<1$.
This uses \eqref{box:gap}. For every $k$, $S^n z$ is
$O_k(\sigma^n)$, including parameter derivatives. Indeed, the value
estimate follows by contraction. At each differentiated order the
term containing the highest derivative of $S^n z$ has coefficient
$D_z S$ of norm strictly below $\sigma$. Other terms have at least
one lower-order derivative of $S^n z$, or are pure parameter
derivatives of $S$ evaluated at $S^n z$, which vanish at $z=0$.
Induction and a geometric sum give the bound. Thus
$A(S^n z)-D=O_k(\sigma^n)$.
The difference
\[
 P_{n+1}-P_n
 =D^{-n-1}(A(S^n z)-D) A(S^{n-1}z)\cdots A(z)
\]
has norm at most $C_k(1+n)^{2k}(\sigma L/\ell)^n$ in $C^k$.
Indeed a fixed-order product derivative differentiates at most $k$
factors and has at most polynomially many terms. Undifferentiated
factors have the indicated norm bounds and derivatives of individual
factors are uniformly bounded. For spatial orders zero and one the
constant in this difference bound tends to zero with spatial $C^2$
proximity to the model, since $\|D_z A\|$ tends to zero. Consequently
$P=\lim P_n$ is smooth, spatially $C^1$ close to the identity,
$P(0)=\mathrm{Id}$, and $P(Sz)A(z)=D P(z)$. Replace $u$ by $P(z)u$,
leaving $z$ unchanged. The new transverse derivative on $u=0$ is
exactly $D$. Reapply the collar construction to the transformed
branches on the desired cube. All strict $C^1$ conditions still hold
after decreasing the original neighborhood.

Write the new cross form as
\[
 u_i=G(u_{i+1},z_i),\qquad z_{i+1}=C(u_{i+1},z_i).
\]
The invariant planes and normalization give, throughout the indicated
domains,
\begin{equation}\label{box:zeros}
 G(0,z)=0,\quad D_uG(0,z)=D^{-1},\quad C(u,0)=0.
\end{equation}
Put $M=\sup_p|\mu_p|$ and $L_*=\inf_p|\Lambda_p|$.
Choose $a,\rho<1$ such that
\begin{equation}\label{box:rates}
 \sup\|D_uG\|<a,\quad \sup\|D_z C\|<\rho,\quad
 M a^2<1,\quad M\rho<1,\quad M/L_*<1 .
\end{equation}
This holds near the original constant model by \eqref{box:gap}.
The second inequality of \eqref{box:gap} may be dropped if the
extra conclusion $M\rho<1$ is unnecessary.

The uniform bounds of Proposition~\ref{box:same} for all the
intermediate variables and factorization at the invariant planes
give
\begin{equation}\label{box:decay}
 u_i=O_k(a^{m-i}),\qquad z_i=O_k(\rho^i).
\end{equation}
For example, write $G(u,z)=\big(\int_0^1 D_uG(tu,z)\,dt\big)u$.
The product of $m-i$ such matrices along the orbit has factors with
norm strictly below $a$ and uniformly bounded derivatives of each
fixed order. The polynomial cost of differentiating the product is
absorbed in the strict rate gap. Factoring $C$ in $z$ proves the
second assertion. The same proof applies to $g^j(u)$, where
$g(u)=G(u,0)$ is the inverse on the unstable plane.

On that plane put
\[
 h(u)=\lim_{j\to\infty}\mu^j\pi_y g^j(u)
 =y+\sum_{j=0}^\infty\mu^{j+1}
 \left(\pi_y g(g^j u)-\mu^{-1}\pi_y g^j u\right).
\]
The scalar remainder $\pi_y g(v)-\mu^{-1}\pi_y v$ is a smooth
quadratic expression in $v$, meaning a bilinear form with smooth
coefficients applied to $(v,v)$. By \eqref{box:decay} the summands
are bounded in $C^k$ by $C_k(1+j)^k(Ma^2)^j$. Thus $h$ is smooth
and $h(g u)=\mu^{-1}h(u)$. The restriction of the chart change
$u\mapsto P(z)u$ to $z=0$ is the identity, so $g$ on the plane
is spatially $C^2$ close to the inverse linear model. The remainder
and its first derivative are bounded by $\varepsilon |v|^2$ and
$2\varepsilon |v|$ with $\varepsilon\to0$. Together with
$\|D_u g^j\|\le a^j$ this proves the asserted spatial $C^1$
closeness of $h$. The normalization at zero is exact.

The function
\[
 R(u,z)=h(G(u,z))-\mu^{-1}h(u)
\]
vanishes at $z=0$ and has zero value and zero first $u$-derivative
at $u=0$ for every $z$, by \eqref{box:zeros}. Twice factoring in
$u$ and once in $z$ makes it a sum of terms $u_i u_j z_l$ times
smooth coefficients (here the subscripts denote components).
Consequently
\[
 \mu^m h(u_0)-h(u_m)
 =\sum_{i=0}^{m-1}\mu^{m-i}R(u_{i+1},z_i)
 =O_k\left((1+m)^{k+1}
        \max(Ma^2,\rho)^{m-1}\right).
\]
Replacing $h(u_0)$ by $y_0$ costs at most
$C_k(1+m)^k(Ma^2)^m$ after multiplication by $\mu^m$.
Finally $G_x(u,z)=\Lambda^{-1}x+R_x(u,z)$ with $R_x$ quadratic
in $u$, so
\[
 \mu^m x_0=(\mu/\Lambda)^m x_m+
       \sum_{i=0}^{m-1}\mu^m\Lambda^{-i} R_x(u_{i+1},z_i).
\]
The sum is bounded in $C^k$ by
$C_k(1+m)^{2k+1}\max(M/L_*,Ma^2)^{m-1}$.
Taking any $\theta$ strictly between
$\max(M/L_*,Ma^2,\rho)$ and one proves \eqref{box:asymptotic}.
\end{proof}

\paragraph{Rescaling.}
A useful feature of the preceding normalization is that $z$ can stay
unscaled throughout. Let
$T(X,Y,Z)=(a_0 X,b_0 Y,Z)$, with $0<a_0\le b_0\le1$ and
$b_0^2/a_0\le1$. In the chart $T$,
\begin{equation}\label{box:dilate}
 \begin{aligned}
 h_T(X,Y)&=b_0^{-1}h(a_0X,b_0Y)=Y+O_k(b_0),\\
 X_0&=\Lambda^{-1} X_1+O_k(b_0^2/a_0),\qquad
 Y_0=\mu^{-1} Y_1+O_k(b_0),\\
 Z_1&=S(Z_0)+O_k(b_0).
 \end{aligned}
\end{equation}
The single-step formulas follow by Taylor expansion of
\eqref{box:zeros}. When $b_0^2/a_0$ is sufficiently small, strict
cross and face margins hold. These cross equations specify the
restriction to trajectories staying in $T(Q)$ at both endpoints.
The same is true for powers formed from the restricted map, by
Proposition~\ref{box:same} and uniqueness in the larger cube. In
particular, \eqref{box:asymptotic} holds uniformly for the restricted
powers, in the $T$ chart with $h_T$. Indeed the first error after
subtracting $(\mu/\Lambda)^m x_m$ and the second error in
\eqref{box:asymptotic} vanish to second order in $u_m$ at zero for
every $z_0$. This follows by linearizing \eqref{box:zeros} on the
orbit $u_i=0$. Taylor's formula with the order $k+2$ bound gives
factors $b_0^2/a_0$ and $b_0$ respectively after substitution and
division, and the term $(\mu/\Lambda)^m X_m$ is exponentially
small. The estimates on $Z_m$ survive directly. The products of
scales $(a_0,b_0)=(\eta^2\delta,\eta\delta)$ under successive
rescalings have ratio $b_0^2/a_0$ equal to the product of the
$\delta$ factors. The coordinate $r=h_T(X,Y)$ parametrizes the
unstable sheet over $X$ and an interval about zero, for instance
$|r|\le1/2$ if the original $C^1$ error is small. Its inverse
$Y=Y(X,r)$ has $|Y_X|$ small and $Y_r$ close to one by implicit
differentiation, uniformly over all these rescalings. At $r=0$ this
gives the strong unstable curve, because the inverse map preserves
$h=0$ and contracts tangentially there at a rate strictly smaller
than $|\mu|^{-1}$ near the fixed point. On the full sheet the inverse
contracts to the fixed point, and $h(g^n u)=\mu^{-n}h(u)$ excludes
faster convergence for $h(u)\ne0$.

For a compact parameter chart, $p=p_*+\omega q$ with $\|q\|\le1$,
$0<\omega\le1$, estimates in $C^k$ above survive substitution.
If $m\omega\to0$, then
\[
 (\mu_{p_*+\omega q}/\mu_{p_*})^{\pm m}
      =1+O_k(m\omega).
\]
Indeed the logarithm of the absolute ratio is $O_k(\omega)$ and
its sign before taking absolute values is positive. Thus at jet
order $k\ge1$ the parameter scale
$\omega=(\eta\delta)^{1/k}$, with $0<\eta\le1$, is sufficient for
$m=O(|\log\delta|)$ as $\delta\to0$.
This analysis concerns a fixed original branch satisfying
\eqref{box:gap}. Applying it to a new mixed index-two periodic
branch would require checking those hypotheses afresh.

\section{Distortion for a dominated stable block and tuning a multiplier}
\label{rn:dist}

Here $I=[-1,1]$, $Z=[-1,1]^{d_s}$, $d_s=\dim M-2\ge1$, $u=(y,z)\in I\times Z$,
and all direct sums carry the maximum norm. We use induced operator norms.
Time runs from left to right in a word.
We extend the scalar distortion estimates of
\cite[equation~(3.1), Lemma~3.30, Proposition~A.1 and Corollary~A.3]{BB}
to a stable block of arbitrary dimension.
In the notation of \cite[\S4.1]{LT}, our $x,y,z$ correspond to
their $y,x,z$.
The estimates below allow nonstationary families.

\paragraph{Hypotheses H.}
Work on a compact parameter chart, with parameters $p$ including any
auxiliary parameters. A finite alphabet of smooth branches has cross forms
\[
  x_i=A_i(x_{i+1},u_i),\qquad
  u_{i+1}=B_i(x_{i+1},u_i)=(b_i,c_i)(x_{i+1},u_i).
\]
They are defined on the full product with values in its interior, extend
smoothly past it, and each form parametrizes a diffeomorphism of its block onto its image. Dependence on $p$ is suppressed.
Assume, with $0<\varepsilon\le10^{-3}$, $0<\alpha$ and $0<Q<1$,
\begin{align}
  \|D A_i\|,\ \|D B_i\|&\le Q, &
  \|D A_i\|,\ \|B_{i,x}\|&\le\varepsilon,\label{rn:H}\\
  |b_{i,y}|&\ge\alpha, &
  \|b_{i,z}\|,\ \|D_u c_i\|&\le\varepsilon |b_{i,y}|.\nonumber
\end{align}
Here $D$ in \eqref{rn:H} denotes all spatial derivatives of order one.
These conditions hold in a $C^1$ neighborhood of the affine forms
$(a_i+\kappa_i x,d_i+\lambda_i y,e_i+L_i z)$ with strict range
margins, $0<|\kappa_i|<\varepsilon$, $0<|\lambda_i|<1$,
$L_i$ invertible and $\|L_i\|<\varepsilon|\lambda_i|$.
A scalar derivative estimate is always made at fixed final $x_n=\xi$.
For a word $w$ of length $n$ denote the composed cross form by
$(A_w,B_w)=(A_w,b_w,c_w)$. Its arguments are $(\xi,u_0)$.

We also allow an incoming smooth family of curves
\[
 u_0=S(x_0,r),\qquad |r|\le r_*,\qquad
 \|S_x\|,\ \|S_r-e_y\|\le 1/10,
 \qquad e_y=(1,0)\in\mathbb R\times\mathbb R^{d_s}
\]
with values in the interior, defined for all $x_0\in I$.
For this boundary condition write
\[
 U_w(\xi,r)=(Y_w(\xi,r),Z_w(\xi,r))=u_n,\qquad
 \bar U_w=U_w(0,0),\qquad a_w=\partial_r Y_w(0,0).
\]
Every quantity here may depend on $p$. We use ordinary joint derivatives
in these arguments, with pure parameter derivatives indicated separately.

\paragraph{Distortion estimates.}
For each fixed $k\ge1$ there are uniform estimates as follows, using at
most $C^{k+2}$ bounds on the letters and curves. Constants may depend on
these bounds, the dimensions, $\alpha,Q,k$ and the chart, but are
independent of $w$ and the endpoints.
\begin{enumerate}
\item All orbit coordinates are jointly bounded in $C^{k+1}$ for
either boundary condition. The two scalar derivatives
$g=\partial_y b_w$ and $g=\partial_r Y_w$ are nonzero. For either choice,
\begin{equation}\label{rn:log}
  \big|\partial_p^i\partial_{\rm space}^j \log |g|\big|
  \le C_k
  \begin{cases}
  1,&|j|>0,\\
  1+n,&|j|=0 ,
  \end{cases}
  \qquad 0\le |i|+|j|\le k+1 .
\end{equation}
The spatial variables are $(\xi,u_0)$ or $(\xi,r)$, respectively.
In particular, at each fixed $p$, throughout the two domains
\begin{equation}\label{rn:comp}
 C^{-1}(\alpha/2)^n\le |a_w|
 \quad\text{and}\quad
 |g|\asymp |a_w|,\qquad |a_w|\le C Q^n .
\end{equation}
The ratios $D_{u_0}B_w/\partial_y b_w$ and
$\partial_r U_w/\partial_r Y_w$ are uniformly bounded in $C^{k+1}$.
Thus $\|D_{u_0} B_w\|\asymp |a_w|$, including the outgoing $z$ block.
\item For any one letter $h$ one has
$|a_{hw}|\asymp |a_w|$. More precisely let $\lambda_h$ be the
simple stable eigenvalue of largest modulus of the fixed point
of $h$. Then for some $0<\theta<1$,
\begin{equation}\label{rn:tune}
 \frac{a_{h^{a+1}w}}{a_{h^a w}}=\lambda_h(1+O(\theta^a)),
 \qquad a\ge 1,
\end{equation}
uniformly in $w$, even for an empty tail, and in $p$.
\end{enumerate}

\paragraph{Orbit estimates.}
Fix $\xi,u_0$. Simultaneously updating the variables
$x_0,\ldots,x_{n-1},u_1,\ldots,u_n$ by the cross equations is a
self-map of the product with Lipschitz bound $Q$ in the maximum norm.
With the curve boundary condition include $u_0$ among the unknowns and
the assignment $u_0=S(x_0,r)$, increasing $Q$ to
$\max(Q,1/10)$ for this calculation. Existence, uniqueness and smoothness
follow by contraction and the implicit function theorem. At each positive
order, the highest derivatives of the solution satisfy a linear system
with inverse bounded by $(1-\max(Q,1/10))^{-1}$. Each component of the
right hand side involves only a bounded number of coordinates of lower
derivatives and derivatives of one letter or $S$. This gives the asserted
uniform bounds by induction.

For later use put $d_i=\min(i,n-i)$ and choose $\rho$ strictly between
$\max(Q,1/2)$ and $1$. A joint derivative of the orbit with at least one
spatial differentiation has size $O(\rho^{d_i})$ at site $i$.
Indeed the linear system above in norm
$\sup_i \rho^{-d_i}\|(x_i,u_i)\|$ has contraction factor at most
$\max(Q,1/10)/\rho$. At first order the forcing acts at the endpoints
or their neighbors. At higher order, each term of the forcing away from
them has at least one lower derivative involving space. This proves the
bound. For two orbits with the same curve boundary and different $\xi$,
the difference is $O(\rho^{n-i})$ by using weight $\rho^{-(n-i)}$.
With fixed $\xi$ and different fixed $u_0$ the difference is
$O(\rho^i)$. These two estimates also follow directly by the mean value
inequality for the cross equations.

\paragraph{One-dimensional factors.}
Write $R_i$ for the row derivative of $x_i$ with respect to $u_i$ for the
suffix, with $\xi$ fixed. Evaluate all letters at the orbit. Then
$R_n=0$ and
\begin{align}
 M_i&=(1-B_{i,x}R_{i+1})^{-1}D_u B_i,\label{rn:M}\\
 R_i&=D_u A_i+A_{i,x}R_{i+1}M_i.\nonumber
\end{align}
Here and below $1$ in a matrix expression is the identity.
Differentiation of the matching equations gives these formulas and
$du_{i+1}=M_i\,du_i$. If $\|R_{i+1}\|\le 2\varepsilon$, then
$\|M_i\|\le Q$ since for each $v$,
\[
 \|M_i v\|\le Q\max(2\varepsilon\|M_i v\|,\|v\|).
\]
Consequently $\|R_i\|\le2\varepsilon$. The right side in the row
recursion is $2\varepsilon$-Lipschitz in $R_{i+1}$, by
$\|D_R M_i\|\le\varepsilon Q/(1-2\varepsilon^2)$.
Furthermore
\[
 N_i=M_i/b_{i,y},\qquad
 \|N_i-e_y e_y^*\|\le 2\varepsilon ,
\]
where $e_y^*$ is first-coordinate projection. This follows by the
Neumann series using
$\|D_u B_i/b_{i,y}-e_y e_y^*\|\le\varepsilon$.

To differentiate with respect to $y_0$, start with $v_0=e_y$.
For the curve use instead
$v_0=(1-S_x R_0)^{-1}S_r$.
In either case $v_0=\gamma_0(1,l_0)$ with
$\gamma_0\in[0.8,1.2]$ and $\|l_0\|\le1/4$. Define
\[
 m_i=e_y^* M_i(1,l_i),\qquad
 (1,l_{i+1})=M_i(1,l_i)/m_i .
\]
Then $|m_i/b_{i,y}-1|\le 2\varepsilon$,
$\|l_{i+1}\|\le 3\varepsilon$, and the slope recursion is
$5\varepsilon$-Lipschitz on the ball $\|l\|\le1/4$, by differentiating
the quotient for $N_i$. We have
\begin{equation}\label{rn:product}
 g=\gamma_0\prod_{i=0}^{n-1}m_i .
\end{equation}
This proves the upper and lower bounds on $|a_w|$.
The row and slope recursions have bounded joint derivatives through
order $k+1$, and derivatives involving space are $O(\rho^{d_i})$.
Indeed at any order the highest derivative propagates with norm at most
$5\varepsilon$ and the remaining terms obey the same bounds by induction,
first for rows then for slopes. The weighted estimate follows from
$5\varepsilon/\rho<1$. Summing the logarithms in
\eqref{rn:product} proves \eqref{rn:log} since
$\sum_i\rho^{d_i}\le2/(1-\rho)$.

For the curve derivative the normalized vector is $(1,l_n)$.
For fixed $u_0$, express vectors in the moving frame
$((1,l_i),\{0\}\times\mathbb R^{d_s})$. The matrix $M_i/m_i$ between
these frames has form
\[
  \begin{pmatrix}1&L_i'\\0&T_i\end{pmatrix},
  \qquad \|L_i'\|,\|T_i\|\le 5\varepsilon .
\]
This follows from the estimate on $N_i$ and the bound on $l_{i+1}$.
Its products have uniformly bounded $C^{k+1}$ norm.
Indeed for a product of $j$ of the $T_i$, at derivative order $d$
the Leibniz rule gives a bound
$C_d(1+j)^d(5\varepsilon)^{\max(j-d,0)}$. The upper right block of
the product of triangular matrices is the sum of $L_j'$ times such
products over initial segments. The change of frame has bounded
derivatives as well. This proves the matrix estimate. To compare the
two scalar derivatives at the same orbit, the initial slopes differ by
at most $1/4$ and their subsequent differences decay by
$(5\varepsilon)^i$. The ratios of the factors in \eqref{rn:product}
therefore have bounded logarithmic sum in absolute value. Finally apply
\eqref{rn:log} over the convex fixed-endpoint domain to compare orbits.
This proves all assertions in the first item.

\paragraph{Prefix comparison and tuning.}
In comparing a common suffix of length $N$ with equal final $\xi$ and
arbitrary admissible initial data, the two orbits have difference
$O(\rho^i)$ counting from the start of the suffix. The rows have the
same estimate by their backward contraction with equal terminal row.
For arbitrary admissible incoming slopes the slope difference is also
$O(\rho^i)$ by forward contraction. Thus corresponding
$\log|m_i|$ differ by $O(\rho^i)$, and their signs agree, since
$b_{i,y}$ is nonzero on the connected spatial domain.
In comparing a common prefix of length $N$ with the same incoming curve
and $r$, but arbitrary terminal $\xi$ and terminal row of norm at most
$2\varepsilon$, the corresponding estimates are $O(\rho^{N-i})$.
This time the orbit estimate uses the common curve, the row comparison
starts at the right boundary, and the incoming $v_0$ is determined by
$R_0$ and the curve. In particular $\log \gamma_0$ differs by
$O(\rho^N)$. All these statements are obtained by summing the same
geometric recursions, since $5\varepsilon<\rho$.
The suffix comparison in \eqref{rn:product} and the one-letter bounds
give $|a_{hw}|\asymp |a_w|$.

For a constant letter $h$ the fixed point exists uniquely by the
one-site contraction. At its constant orbit take the fixed row $R_*$ of
\eqref{rn:M} and then the fixed slope $l_*$. The plane
$dx=R_*\,du$ is invariant and its restriction $M_*$ contracts.
The complementary quotient expands, since the identity
\[
 dx_i-R_*du_i=A_{i,x}(1-R_*B_{i,x})^{-1}
                  (dx_{i+1}-R_*du_{i+1})
\]
holds there. The triangular form above shows that
$m_*=e_y^* M_*(1,l_*)$ is the simple largest-modulus eigenvalue of
the restriction, all others having modulus at most
$5\varepsilon |m_*|$. This identifies $m_*=\lambda_h$.
On a segment of $a$ copies of $h$ in any of our orbits, the factors
$\log|m_i|$ differ from $\log|\lambda_h|$ by
$O(\rho^i+\rho^{a-i})$. Indeed compare with the constant orbit using
both endpoints as forcing, then use the row and slope recursions with
bounded boundary values.

Compare now $h^{a+1}w$ with $h^a w$. Align the first $\lfloor a/2\rfloor$
letters from the left and all remaining letters of the shorter word from
the right. On the first part use the prefix comparison on the common
$a$ copies of $h$, and on the second use the suffix comparison on the
common $h^a w$. The total error in log moduli, including initial factors,
is $O(\rho^{\lfloor a/2\rfloor})$, independently of the length of $w$.
The unmatched middle factor of the longer word is
$\lambda_h(1+O(\rho^{\lfloor a/2\rfloor}))$ with its sign.
This proves \eqref{rn:tune} with $\theta=\sqrt\rho$.

\paragraph{Grouping letters.}
A system satisfying \eqref{rn:H} with $\varepsilon\le10^{-5}$ can be
grouped into words of any one fixed length $d\ge1$, and the result
satisfies \eqref{rn:H} with $\varepsilon'=10^{-3}$, $Q'=Q$ and
$\alpha'=(\alpha/2)^d$. Indeed a spatial variation of endpoints of norm
one gives orbit variations of norm at most one by the maximum principle
in the cross equations, and hence cross derivative norm at most $Q$
and $\|D A_w\|\le\varepsilon$. With $u_0$ fixed one has
$\|\partial_\xi B_w\|\le2\varepsilon$ by induction: at each step
$u_i$ depends on $x_i$ with derivative at most $2\varepsilon$, whence
$\|dx_i\|\le \varepsilon\max(\|dx_{i+1}\|,2\varepsilon\|dx_i\|)$
and $\|du_{i+1}\|\le\varepsilon\|dx_{i+1}\|+2\varepsilon\|dx_i\|$.
For the remaining bounds the triangular product with $l_0=0$ has
upper right norm $\le5\varepsilon/(1-5\varepsilon)$ and lower right
norm $\le5\varepsilon$ before changing the final frame, with
$\|l_n\|\le3\varepsilon$. This gives the two relative derivative bounds.

\paragraph{Approximation of an infinite past.}
Given a left-infinite word $\omega$, let $V_\omega(\xi)$ be the final $u$
on the unique bounded orbit with this past. The contraction and
derivative proof above applies in the Banach space of bounded sequences:
the substitution operator is jointly smooth locally, by uniform
Taylor estimates on the finite list of letters with collars. At every
parameter the image has a uniform interior margin. In particular these
graphs have uniformly bounded $C^{k+1}$ norm.
For every suffix $w$ of $\omega$ and every word $v$ of bounded length
(possibly empty), put $n=|w|$. Then for $|i|\le k$,
\begin{equation}\label{rn:tail}
 \left|\partial_p^i\big(\bar U_{vw}(p)-V_\omega(0,p)\big)\right|
 \le C_k (1+n)^{|i|}|a_w(p)|.
\end{equation}
In fact the constant is independent even of the length of $v$.
Both quantities are given by $B_w(0,u)$ with initial data at the
start of the common suffix supplied by the two orbits. These data have
uniform derivatives. Integrate $D_u B_w$ along the segment joining
them. The normalized matrix estimate, \eqref{rn:comp}, and differentiation
of the exponential of \eqref{rn:log} give the bound. The same proof
applies between two finite prefixes. It also proves continuity of the
infinite-past graphs and their jets in the symbolic topology.
In particular, if $\omega$ has vanishing height jet of order $k-1$ and
$|a_w|\asymp\delta$, then for fixed $\eta>0$ the difference of the
order-$j$ derivatives in $q$, at $q=0$, divided by $\delta$, is
$O(((1+n)(\eta\delta)^{1/k})^j)$ under
$p=p_0+(\eta\delta)^{1/k}q$. This is bounded for $j=0$ and tends
to zero for $1\le j\le k$. The original order-$k$ derivatives also
converge before scaling. Logarithmic derivatives in the original
parameter are in general unbounded: already for identical affine
letters with multiplier $\lambda(p)$ the first log derivative is
$n\lambda'(p)/\lambda(p)$.

\paragraph{A negative return slope without a weak source.}
Fix one parameter, $\mu<-1$, and a letter $h$ with
$\log|\lambda_h|/\log|\mu|$ irrational. For every open interval
$L\Subset(-1,0)$ there is a finite list of even integers $a\ge0$
such that, for every sufficiently long $w$, a choice from this list
and an integer $m\ge1$ satisfy
\begin{equation}\label{rn:irr}
  \mu^m a_{h^a w}\in L .
\end{equation}
One can moreover require the slope to be in a fixed compact subinterval
of $L$. To see this, reduce log moduli modulo $2\log|\mu|$. For even
$a$, the sign of $a_{h^aw}$ is the sign of $a_w$ by
\eqref{rn:product}, so the required parity of $m$ is fixed.
Choose an interval strictly inside $\log|L|$ and take a finite
initial segment of the irrational rotation by $2\log|\lambda_h|$
which is a net on the circle with mesh less than a quarter of its
length. For a sufficiently large even $A$, the log moduli at
$a=A,A+2,\ldots,A+2N$ differ from the translated rotation segment
by $O(\theta^A)$, by the summable errors in \eqref{rn:tune}, uniformly
in $w$. Use the net with the target shifted by the prescribed parity
times $\log|\mu|$. This selects $a,m$, and $m\to\infty$ uniformly
since $|a_{h^a w}|\le C Q^{|w|}$. In particular, if $w$ is a shortest
suffix at which $|a_w|\le\delta$, then
\[
 |a_{h^a w}|\asymp |a_w|\asymp\delta,\qquad
 |\mu|^{-m}\asymp\delta,\qquad |w|+m=O(1+|\log\delta|).
\]
For the lower bounds use the one-letter comparison a bounded number
of times. Constants may depend on the parameter and $L$ through the
finite list. No uniform Diophantine estimate is needed. A finite list
and these bounds can be used simultaneously for any finite collection
of such tests, by taking the worst constants.

\section{The mixed return in a stable block of arbitrary dimension}
\label{rn:ren}

We adapt the return estimates of \cite[Lemmas~7.21 and~7.22]{BB}
to the mixed coordinates of Section~\ref{box:section}.
We use the following input on the index-two branch $E$.
In coordinates with $W^s(E)=\{x=y=0\}$ and
$W^u(E)=\{z=0\}$ the cross forms of $E^m$ on the whole indicated
range of endpoints satisfy
\begin{equation}\label{rn:Ein}
 x_0=\mu(p)^{-m}o(1),\qquad
 y_0=\mu(p)^{-m}(h_p(x_1,y_1)+o(1)),\qquad z_1=o(1)
\end{equation}
for final $(x_1,y_1)$, initial $z_0$, and $\mu(p)<-1$.
Here $h_p(0,0)=0$ and $h_p$ is sufficiently $C^1$ close to $y$
that $h_p(x,Y_p(x,r))=r$ defines the incoming graphs
$S(x,r)=(Y_p(x,r),0)$ of the preceding section for $|r|\le r_*$.
Fix any finite derivative order $K\ge1$. We require all errors to tend
to zero in $C^K$ of the free spatial
variables and parameters, or just after the parameter rescaling below.
Proposition~\ref{box:powers} and \eqref{box:dilate} give these
hypotheses for every fixed diagonal rescaling used below.
Throughout these rescalings the $z$ block stays at its original scale.

\paragraph{Choice of scales.}
Let $k\ge1$ be the jet order, independent of $K$, and fix a compact
interval $L_0\subset(-1,0)$.
Let $w,m$ and a base parameter $p_0$ be chosen so that
\[
 |a_w(p_0)|\asymp\delta,\qquad
 \ell=\mu(p_0)^m a_w(p_0)\in L_0 .
\]
Here $w$ includes any tuning prefix. Use comparison constants fixed
before $\eta$ and $\delta$. All estimates below hold as
$\delta\downarrow0$ for fixed sufficiently small $\eta>0$, then
$\eta\downarrow0$. Set
\[
 t=\eta\delta,\qquad b=\eta^2\delta,\qquad
 p=p_0+t^{1/k}q,\qquad (x,y,z)=(b X,tY,Z).
\]
The rescaling applies to the family parameter. Auxiliary translation
parameters can be held fixed anywhere in a compact chart. The estimates
are uniform over those values, the choice of base point, and the words,
provided the comparisons, margins, $C^{K+2}$ bounds on the letters and
incoming graphs, and \eqref{rn:Ein} are uniform. The branch $E$ and its
chart may also vary in such a smooth family. Derivatives in unscaled
auxiliary parameters are not included in the return estimates. Work
on a fixed bounded $q$-box inside the extended parameter chart. For the branch $E^m w$, with intermediate orbit at
the junction near $h_p=0$, the following cross formulas hold:
\begin{align}
 X_0&=o_\delta(1),\label{rn:out}\\
 Y_2&=\bar Y_w(p)/t+\ell Y_0+O(\eta)+o_\delta(1),\nonumber\\
 Z_2&=\bar Z_w(p_0)+o_\delta(1).\nonumber
\end{align}
Here $\bar Y_w,\bar Z_w$ denote the components of $\bar U_w$.
All errors are in $C^K$ jointly in the free data
$(X_2,Y_0,Z_0,q)$ with spatial variables on the unit box.
The $O(\eta)$ constant depends only on the fixed comparisons,
$k,K$, the chart, $L_0$ and the estimates above. The $o_\delta(1)$
may depend also on $\eta$. We assert the formulas for the smooth
endpoint relation before imposing the final height constraint.
Only parameters where the image lies in the desired box are
retained as return branches.

\paragraph{Proof.}
Apply the distortion estimates with order $K$. Put $n=|w|$. We have $m+n=O(1+|\log\delta|)$ by
\eqref{rn:comp} and compactness. In particular
\begin{equation}\label{rn:slow}
 \frac{\mu(p)^m}{\mu(p_0)^m}=1+o_\delta(1),
 \qquad \frac{a_w(p)}{a_w(p_0)}=1+o_\delta(1)
 \quad\text{in } C^K(q).
\end{equation}
Indeed, for either ratio the log of its modulus is
$O((1+n+m)t^{1/k})$ by the mean value theorem and
\eqref{rn:log}, and its positive-order derivatives of order $j$
are $O((1+n+m)t^{j/k})$. The signs cannot change in the chart.
The same reasoning and the normalized matrix estimate show that
$D_u B_w/\delta$ is bounded in $C^K(\xi,u,q)$, and
$\partial_r^2 U_w/\delta$ is bounded in $C^K(\xi,r,q)$.
For the latter use one additional derivative in \eqref{rn:log}.

Set $\xi=b X_2$ and $r=h_p(x_1,y_1)$. Equation \eqref{rn:Ein} gives
$z_1=R_m(x_1,r,Z_0,p)$ with $R_m=o_\delta(1)$, and matching gives
\begin{align*}
 x_1 &= A_w(\xi,Y_p(x_1,r),R_m(x_1,r,Z_0,p)),\\
 r &= t\mu(p)^m Y_0+o_\delta(1).
\end{align*}
The second error is a smooth $o_\delta(1)$ in $(x_1,r,Z_0,q)$.
Since $|t\mu(p)^m|=O(\eta)$, for sufficiently small $\eta$ and then
$\delta$ these equations are a contraction on
$I\times[-r_*,r_*]$. For the first row use
$\|D_u A_w\|\le2\varepsilon$ and the stated bounds on $S$.
The range in the first component has a uniform interior margin from
the first letter. The solution and its derivatives through $K$ are
bounded by the uniform inverse argument above. Write
$r_0=t\mu(p)^m Y_0$. Suppressing $R_m$ and the second error changes
the solution by $o_\delta(1)$ in $C^K$, as is seen by successively
differentiating and using the contraction inverse. In this comparison
the unperturbed right sides have bounded $C^{K+1}$ norms, so evaluation
at nearby arguments is uniform through order $K$. The resulting
input $u_1$ to $w$ has changed by $o_\delta(1)$.
Consequently
\[
  (y_2,z_2)=U_w(\xi,r_0)+\delta o_\delta(1)
\]
in $C^K$, by integrating the bounded matrix $D_u B_w/\delta$.
The first component $x_0/b$ tends to zero by \eqref{rn:Ein},
\eqref{rn:slow} and $|\mu(p_0)|^{-m}/b=O(\eta^{-2})$.

Changing $\xi$ to zero in $U_w$ costs $O(b)$ by the uniform
$C^{K+1}$ bounds. Taylor's integral formula in $r$ gives
\[
 U_w(0,r_0)=\bar U_w(p)+\partial_r U_w(0,0,p)r_0+O(\delta\eta^2)
\]
in $C^K$, since $\|r_0\|_{C^K}=O(\eta)$. Divide the first component
by $t$ and use \eqref{rn:slow}. The last block needs no division,
and $\bar Z_w(p)-\bar Z_w(p_0)=O(t^{1/k})$ in $C^K(q)$ by uniform
parameter bounds. This proves \eqref{rn:out}.

\paragraph{Margins and iteration.}
If $|\bar Y_w(p_0)|/t+|\ell|\le 1-\sigma$ for fixed $\sigma>0$,
the return has full mixed domain and strict range margins on a
neighborhood of $q=0$, for sufficiently small $\eta$ and then $\delta$.
Indeed $\bar Z_w$ is in the image range of the last letter, a compact
subset of the open block. Only the spatial derivatives in
\eqref{rn:out} matter for \eqref{rn:H}. As $|\ell|$ is bounded away
from zero and one, these inequalities hold with any prescribed small
$\varepsilon$, with a new $Q<1$ and a positive $\alpha$. The mixed
parametrization is embedded: its map to the initial point is a smooth
right inverse to the map sending an initial point to its final $X$
and initial $(Y,Z)$ along the given itinerary. The dimensions are
equal, so it is an injective immersion. Composing with the diffeomorphism
on the selected itinerary gives the output embedding.
These are restrictions of the indicated iterates. No assertion about
other sheets of the iterate is necessary. For a finite choice of words
one takes a common sufficiently small parameter neighborhood.
The next step of the construction uses these as a new fixed finite
alphabet. Higher derivatives of its letters may be large.
No uniform bound as the number of induction steps tends to infinity
is assumed.

\paragraph{Scope.}
Section~\ref{sec:ind} supplies the incoming jets and the irrationality
condition anew at every step. For the applications of \eqref{rn:out},
for any fixed $j\ge0$, using $K=k+j$ in \eqref{rn:out} gives bounds
for $j$ derivatives of the induced jet equations on compact sets, by
the chain rule. If the height terms $\bar Y_w(p)/t$ are bounded in
$C^{k+j}$ there, the errors in those jet equations remain
$O(\eta)+o_\delta(1)$. For the height term itself a bound on its
$k$-jet at $q=0$ suffices for this conclusion on bounded $q$-boxes:
derivatives in $q$ of order $d\ge k$ are
$O(t^{d/k-1})$ by the original unscaled $C^{k+j}$ bounds, and lower
orders follow by Taylor's formula.

\section{A local configuration on any manifold}\label{sec:model}
We specify all maps on slightly enlarged closed blocks inside a
single coordinate ball. Use two disjoint copies of a unit cube,
the first with coordinates $(x,y,z)$ as above, and the second
with $(u,v)\in I\times I^{m-1}$, containing a saddle $Q_*$.
Use the following list.
\begin{enumerate}
\item In the first cube take the four branches \eqref{box:H} with
$a_i=.25,.32,.39,.46$, in two consecutive pairs, each implementing
$b_i=\pm .18$, $c_i=.6$, $\kappa_i=10^{-7}$. Write $\alpha,\beta$
for the two pairs. The intervals $\pm.18+.6(-.4,.4)$ cover
$[-.4,.4]$ with a strict margin. Add \eqref{box:E} with
$\Lambda=100$, $\mu=-1.05$. Use stable offsets $d_i$ on the first
$z$-axis at $.15,.30,.45,.60$ and matrices $10^{-8}$ times the
identity, with one reflection for $E$ to make its determinant
positive. Domains are the input boxes of the cross maps.
\item In the second cube take the branch
$(u,v)\mapsto(4u,10^{-3}v)$ on $|u|\le1/4$. An exit branch
$R$ on $|u-.65|\le .05$ sends this strip across the first cube
with $x=(u-.65)/.05$, $(y,z)=(0,-.4 e_1)+.01v$.
\item A transition $T$ on $|x+.55|\le .05,\ |y-.2|\le .05$,
$\|z\|\le1$, sends this block into the second cube by
\[
 u=y-.2+(x+.55)^2,\quad v_1=.4-.1(x+.55),\quad v'= .01 z .
\]
Thus the outgoing unstable sheet of $E$ meets a fold for the
return to $Q_*$. Here $v'$ denotes the last $m-2$ entries of $v$.
\end{enumerate}
The prescribed inputs are pairwise disjoint, as are the images,
including those of $R,T$. All Jacobians are positive. Choose collars
small enough to preserve these properties. To realize the list
simultaneously by a compactly supported smooth diffeomorphism,
isotope the inclusions on slightly enlarged blocks to the given
embeddings. First shrink the blocks homothetically to tiny copies
about their centers. Move these copies to the destination centers
along paths of distinct points, using intermediate parking positions
if necessary. Such paths exist inside a ball of dimension at least
two by moving one point at a time around finitely many others.
For sufficiently small copies the paths have disjoint moving blocks.
Change their frames to the prescribed differentials along paths in
$\mathrm{GL}^+(m)$, and interpolate to the actual maps on the tiny
copies, an embedding isotopy by $C^1$ closeness after rescaling.
Finally expand by applying each prescribed embedding to the increasing
concentric subblocks of its domain. These paths can be parametrized
smoothly with stationary endpoints. The velocity fields defined on
the moving collars, multiplied by cutoffs transported from the original
blocks and extended by zero, have a compactly supported flow giving
the desired extension on the smaller blocks.

Take a sufficiently small spatial $C^2$ neighborhood on these
collars, intersected with $\operatorname{Diff}^r(M)$. All subsequent
strict smallness conditions at the initial scale involve only the
fixed model. In particular we keep \eqref{box:gap}, $1<|\mu_p|<1.1$
with $\mu_p<0$, the initial bounds \eqref{rn:H} with
$\varepsilon=10^{-5}$ after normalization, and strict crossing,
transition and fold margins. For the latter, straighten the stable
and unstable graphs of $Q_*$ as for the first chart change in
Proposition~\ref{box:powers}. Its branch is still $C^2$ close to
the linear branch. The image of $\{v=0\}$ by $R$ crosses the first
cube horizontally, with arbitrarily small slope in the normalized
chart. On $z=0$ the chart of $E$ is spatially $C^2$ close to the
identity, so the first coordinate of $T$ there still has a
nondegenerate critical point at level zero along a nearby level
curve of $h$. Indeed $h$ is $C^2$ close to $y$ on this sheet:
in the series for $h$, $D^2 g^j$ is $O(a^j)$ by the geometric
recursion for the second derivative of an iterate, and the quadratic
remainder has small $C^2$ norm. Twice differentiating the series
thus costs a summable $O((Ma^2)^j)$ times that small norm. The
critical point and level follow by the implicit function theorem
in $(x,h)$, because the two equations at the model are
$h-.2+(x+.55)^2=0$ and $2(x+.55)=0$.

Let $K(f)$ be the full shift on the four original $H$ branches
from Proposition~\ref{box:same}, using fixed original coordinates.
Its continuation depends continuously on the map by the uniform
contraction proof. Using a slightly smaller or larger collar or the
normalized chart gives the same coded orbits, by uniqueness on
the enlarged blocks and the strict interior margins. We use only
this horseshoe. In particular we will prescribe a long finite
itinerary in it on the way from $R$ to an induced system. This
avoids any need to deduce homoclinic relations from symbolic overlap.

\section{Activation of finite jets by crossing discs}
\label{act:section}

Proposition~\ref{act:cover} is the analogue for crossing discs of
the fundamental property of Berger's parablenders \cite[\S2]{Be16}.
Here the choice of a past makes the parameter jet of the central
separation between an unstable curve and a prescribed disc vanish,
as expressed by \eqref{act:hit}. To obtain this past we use the
covering argument in jet space of \cite{BCP17}, adapting
\cite[Proposition~3.20]{BB} to the disc geometry of
\cite[\S\S2.2--2.3]{LT}.
The criterion uses only finitely many inverse steps at a time. In particular
the $z$-locations of the branch images can be disjoint.

Use the cube and maximum norms of Section~\ref{box:section}.
Let $q\in\mathbb R^D$ be parameters centered at zero and
$J^k$ the space of scalar Taylor polynomials of total degree at most
$k$, $k\ge0$, with a fixed norm dominating absolute value at zero.
We denote the jet of $g$ by $j^k g$. A disc germ is given by
\[
 (x,y)=(\xi(q,z),\nu(q,z))=:D_0(q,z),\qquad z\in Z,
\]
with $D_0(0,Z)\subset\operatorname{int}I^2$.
Use germs extending as $C^{k+1}$ maps on neighborhoods, and set
\begin{align*}
 [D_0]_* &=
 \max_{\substack{|i|\le k,\ |j|\ge1\\|i|+|j|\le k+1}}
 \sup_{z\in Z}\big|\partial_q^i\partial_z^jD_0(0,z)\big|,\\
 v(D_0)&=j^k\nu(\cdot,0),\qquad
 w(D_0)=j^k\xi(\cdot,0).
\end{align*}
The mixed bounds can be measured by operator norms. Their sum
with the norms of the two jets at $z=0$ controls every indicated
derivative on $Z$, including pure $q$-derivatives up to order $k$,
by integration. All conclusions below also hold in the jet space
with these mixed bounds, using representatives when convenient.

Consider any finite list of index-one branches with mixed equations
\[
 (x_0,y_1,z_1)=(A_i,Y_i,Z_i)(q,x_1,y_0,z_0)
\]
satisfying \eqref{box:cross}. Assume their cross functions are
$C^{k+1}$ close near $q=0$, on the whole spatial box, to
\begin{equation}\label{act:model}
 (0,\ b_i(q)+c_i y_0,\ d_i),\qquad
 0<|c_i|<1,\quad |b_i(0)|+|c_i|<1,\quad
 d_i\in\operatorname{int}Z.
\end{equation}
Only derivatives at $q=0$ enter the estimates. The displayed limits
need not themselves define diffeomorphisms. One may also take
$d_i=d_i(q)$ with given $C^{k+1}$ bounds. Set
$\Phi_i(v)=j^k b_i+c_i v$ on $J^k$. For chronological words
$u=i_1\cdots i_L$, set
$\Phi_u=\Phi_{i_L}\circ\cdots\circ\Phi_{i_1}$.

\begin{proposition}\label{act:cover}
Let $V$ be a closed ball centered at zero of radius $0<R<1$
in $J^k$. Suppose a finite collection $\mathcal W$ of nonempty
words satisfies
\begin{equation}\label{act:strict}
 V\subset\bigcup_{u\in\mathcal W}\Phi_u(\operatorname{int}V).
\end{equation}
In particular the words can be pairs, with $c_i=-a_i<0$.
There are $0<R_x<1$ and arbitrarily small $\beta>0$ such that
for sufficiently close actual cross functions every disc satisfying
\begin{equation}\label{act:disc}
 v(D_0)\in V,\qquad \|w(D_0)\|\le R_x,\qquad [D_0]_*\le\beta
\end{equation}
admits a left-infinite history obtained by successively pulling back
through words of $\mathcal W$. Every pullback is a full disc over $Z$.
At word boundaries after the first pullback word the inequalities
\eqref{act:disc} hold with a uniform strict margin. At intermediate
letters the two jets are bounded, the values stay uniformly inside
$I^2$, and the mixed bounds can be kept below $\beta$.
The construction is open for prescribed finite pullback words chosen
by the strict rule, followed by arbitrary further applications of
that rule. The closeness threshold depends only on the finite data,
the order, dimensions, chosen margins and $\beta$.

If $V_\omega(q,x)=(V_\omega^y,V_\omega^z)(q,x)$ is the unstable
graph of the resulting past, then the equation
\[
 x=\xi(q,V_\omega^z(q,x))
\]
has a unique solution $x_*(q)$ near $q=0$ with values in $I$, and
\begin{equation}\label{act:hit}
 j^k\left[
 V_\omega^y(q,x_*(q))-
 \nu(q,V_\omega^z(q,x_*(q)))\right]=0 .
\end{equation}
In particular, for the disc $x=y=0$ this gives
$j^k V_\omega^y(\cdot,0)=0$.
\end{proposition}

\begin{proof}
For each $v\in V$ there is $u\in\mathcal W$ with
$\Phi_u^{-1}v$ in $V$ by a uniform positive margin. Indeed take
the minimum over $v$ of the continuous positive function
$\max_{u\in\mathcal W}(R-\|\Phi_u^{-1}v\|)$.
Use choices with margin at least half that minimum.
All intermediate ideal inverse jets are bounded uniformly,
since there are only finitely many partial words. Moreover their
values at zero remain strictly inside $I$ by a uniform margin:
each is a forward image of the innermost jet by a partial word,
and \eqref{act:model} maps $I$ strictly inside $I$ in the value
coordinate. This includes the ideal inverse value for every
individual inverse step.

We detail the passage to actual discs. Write $D=(\xi,\nu)$ for the
current disc and suppress the letter index. The matching equations
with free $z_0$ are
\begin{align}
 0&=Y(q,\xi(q,z_1),y_0,z_0)-\nu(q,z_1),\label{act:match}\\
 z_1&=Z(q,\xi(q,z_1),y_0,z_0),\nonumber\\
 x_0&=A(q,\xi(q,z_1),y_0,z_0).\nonumber
\end{align}
In particular, the first two equations are solved for $(y_0,z_1)$
and the third then gives the new disc $D'=(x_0,y_0)$.
Let $e$ bound the $C^{k+1}$ errors relative to \eqref{act:model}.
Suppose the two current jets are bounded by a fixed constant,
$[D]_*\le\beta$ and the ideal inverse value
$(\nu(0,0)-b(0))/c$ lies in $I$ with a fixed interior margin.
At $q=0$ the update
\[
 (y_0,z_1)\longmapsto
 \big(y_0-(Y-\nu)/c,\ Z\big)
\]
on $I\times Z$ is within $O(e+\beta)$ of the constant pair
$((\nu(0,0)-b(0))/c,d(0))$ and has derivative $O(e+\beta)$.
Thus it is a strict contraction into the interior for small $e,\beta$.
The solution extends to a germ by the implicit function theorem and
compactness of $Z$. Its graph parametrizes precisely the preimage
in the specified branch at $q=0$ and after shrinking the germ.

Here are the quantitative estimates, with constants uniform for
the bounded class just described:
\begin{equation}\label{act:estimate}
 \|v(D')-\Phi_i^{-1}v(D)\|\le C(e+\beta),\qquad
 \|w(D')\|\le Ce,\qquad [D']_*\le Ce .
\end{equation}
To see this, differentiate the two matching equations at $q=0$
through total order $k+1$, using at most $k$ parameter
differentiations. This collection of derivatives is closed under
the chain rule here, because $q$ itself is independent of $z_0$.
The highest derivatives of the solution have the same invertible
linear system, with uniform inverse bound from the contraction.
Starting with the value bound yields uniform bounds on every
indicated derivative. Substitution then gives
$z_1=d(q)+O(e)$ and $x_0=O(e)$ in this entire collection.
Also
\[
 c y_0=\nu(q,z_1)-b(q)+O(e).
\]
In pure parameter derivatives through order $k$, replacing
$\nu(q,z_1)$ by $\nu(q,0)$ costs $O(\beta)$, by the mixed
bounds and the mean value theorem. In derivatives with at least
one $z_0$ differentiation, every term of $\nu(q,z_1)$ contains
a derivative of $z_1$ involving $z_0$, hence is $O(e)$.
This proves \eqref{act:estimate}. No bound on a pure
$(k+1)$-st parameter derivative of the incoming disc is used.

Over a whole selected word the errors in the central jet are
$O(e+\beta)$ with a constant depending on the maximal word length
and $\min |c_i|$. This follows by the affine inverse formulas and
induction, enlarging the ideal bounds by one and retaining half
the ideal value margins at each step. Fix, for example, $R_x=1/2$.
Choose $\beta$ small for these margins and the strict final jet
inclusion, and then $e$ so small that $Ce<\min(\beta/2,R_x/2)$
and all those margins persist. This proves induction over the words.
All actual finite matching conditions are strict, hence persist
under small perturbations by continuity of the equations in the
indicated derivatives. If a desired finite suffix ends in the
middle of a word one may first retain that entire word. One can
also restart the rule with any new disc satisfying \eqref{act:disc}
at a word boundary. This statement concerns the choice of inverse
branches. Replacing a pulled-back disc itself generally changes the
terminal disc.

For the jet assertion, write $D_{-n}$ for the exact inverse disc at
depth $n$. Taking $z=0$ on $D_{-n}$ gives a point lying on the horizontal
graph constant in $x$ with value
$W_{-n}(q,x)=(\nu_{-n}(q,0),0)$. Its parameter jets are uniformly
bounded through order $k$. More generally any incoming sheet
$z=T(q,x,y)$ of slope at most one with bounded derivatives through
order $k$ and interior range intersects that disc, since
$z=T(q,D_{-n}(q,z))$ is a contraction at zero. Taking the horizontal
graph constant in $x$ through the intersection again gives uniform
jet bounds by implicit differentiation. In either construction the
resulting point follows the selected orbit segment and lands exactly
on $D_0$ as a germ.

We show why this suffices, and what holds for an arbitrary incoming
horizontal graph. At the start of the chosen $n$-letter suffix impose
$(y,z)=W_{-n}(q,x)$, and at its end impose $x=\xi(q,z)$, leaving
the terminal $y$ free. Assume bounded joint derivatives of $W_{-n}$
through order $k$ at $q=0$, a common spatial slope bound $l<1$,
and values in the box. Solve all the cross equations simultaneously
as in Proposition~\ref{box:same}, adding these two boundary updates.
This is a contraction at zero with uniform constant $Q_*<1$ since
$\|D_z\xi\|\le\beta$. All derivatives through order $k$ at zero are
uniformly bounded by implicit differentiation. For the infinite past
the same construction omits the incoming boundary, and yields
precisely the solution $x_*$ of the proposition.

For clarity, fix $Q_*<\tau<1$. Compare the finite solution with the
last $n$ steps of the infinite one, numbering the sites $i=0,\ldots,n$
from the incoming end. Value differences are $O(\tau^i)$ since the
supremum norm with weights $\tau^{-i}$ gives contraction bound
$Q_*/\tau$ and the only boundary discrepancy is at $i=0$.
The same estimates hold for parameter derivatives through order $k$
at zero. Indeed at each order use the linearization at the finite
solution for the differences of highest derivatives. Away from the
incoming boundary the remaining terms are $O(\tau^i)$ by the
lower-order estimates and bounded derivatives of the cross maps
and terminal graph through order $k+1$. The incoming forcing is
bounded without a comparison estimate. Inverting in the same weighted
norm proves the assertion. Consequently the terminal residual
$y-\nu(q,z)$ converges in jets with error $O(\tau^n)$ to the
left side of \eqref{act:hit}. For the constant incoming graphs above
this residual vanishes at every finite stage. The limit therefore
vanishes, proving \eqref{act:hit}. For any other uniformly bounded
incoming horizontal graphs as stated, one obtains the same exponential
jet approximation. A horizontal curve alone need not meet an arbitrary
finite inverse disc, since there remains one scalar equation.
\end{proof}

\paragraph{The initial level.}
At $k=0$ one may replace the first component of \eqref{act:model}
by $a_i+\kappa_i x_1$, $0.2\le a_i\le0.55$,
$|\kappa_i|\le 0.05$, and use $R_x=0.8$. In this case $|x_0|$ is
at most $0.60+e$ in \eqref{act:match}, and
$\|\partial_{z_0}x_0\|=O(e)$ because
$\partial_{z_0}z_1=O(e)$. The rest of the argument is unchanged.
For the two central maps $v\mapsto0.6v\pm0.18$ take
$V=[-0.4,0.4]$. The images of its interior are
$(-0.42,0.06)$ and $(-0.06,0.42)$, giving strict covering by
single letters. Independent output offsets $d_i$ in a fixed compact
subset of $\operatorname{int}Z$ are allowed, as are sufficiently
small linear stable terms and genuinely coupled spatial perturbations.
The disc $x=y=0$ is admissible, as is every sufficiently small
$C^1$ perturbation of it. In particular this applies to the stable
disc of the index-two branch in the chart of
Proposition~\ref{box:powers}.

\section{Independent displacements and induction on jet order}\label{sec:ind}
In this section all local families are smooth. We follow the
inductive step of Berger and Biebler \cite[Theorem~7.1]{BB}.
We keep $E$ fixed during each return calculation and use
\eqref{rn:irr} to tune the central slopes of the paired returns. Let $d=\dim P\ge1$. Use $J^k$ for the scalar parameter
jets at a specified point, identified with Taylor polynomials in
the displacement variable, $J_k=\dim J^k$, and $L_k$ for the
homogeneous terms of degree $k$. We use the splitting
$J^k=J^{k-1}\oplus L_k$ in a parameter chart.

\begin{proposition}[Preparation]\label{prop:prepare}
Fix a finite integer $s\ge1$ and a desired finite number $N$ of
systems. On compact interior parameter cubes, after an arbitrarily
small smooth perturbation, except for an arbitrarily small measure
of parameters, there are neighborhoods with $N$ systems of
index-one returns satisfying \eqref{rn:H} and the strict order-$s$
disc covering of the preceding activation argument for the target
$x=y=0$. Each system is in a diagonal rescaling of the same normalized
$E$ chart with $z$ unchanged. Its letters are actual finite words
in the original branches, and end with original $H$ words identifying
the system. These terminal words can be chosen from disjoint classes
for all $N$ systems. At each successful parameter the covering has
strict margins in a fixed smooth chart and persists under joint
$C^{s+1}$ perturbations there for targets sufficiently close to the
original stable disc in that topology.
\end{proposition}

\paragraph{Terminal words and implementation.}
For each of $N\prod_{k=1}^s(J_k+1)$ initial systems assign a distinct
word of length $l$ on $\alpha,\beta$, with $l$ large enough.
Its letters are all length-$l$ words in the original $H$ branches
respecting the successive pair choices. This gives
\eqref{rn:H} by grouping, and order-zero covering by successive
one-step pulls, beginning with the last prescribed pair.
Each system at later stages is formed by combining a disjoint
group of earlier systems. The last $l$ original letters of each
return identify its original class, hence identify its group at
every coarser level. All our words are chronological.

Consider one stage with finitely many systems of letters on a compact
parameter patch. Each letter, including its intermediate trajectory,
stays in prescribed original branch blocks. Every letter ends with
$l$ original $H$ symbols. There is a uniform finite bound on the
lengths of strings of $E$ in arbitrary concatenations. Work on
slightly enlarged collars when needed. A point sufficiently close
to $\{x=y=0\}$, for all $z$ in the relevant compact interior, has
an arbitrarily prescribed finite number of next iterates in the
original $E$ branch, by stability of this disc for that time.
In particular choose this number larger than the preceding bound.
Then no interior stage of any concatenation, including its initial
point, can be in this tube: it has a prescribed $H$ visit before
that time, even near the end of the word. At final points in this
tube the distinct classes are separated by their last $l$ visits,
since the map is invertible and original input strips are disjoint.
The same separation holds uniformly on sufficiently small collars of
these compact sets of endpoints, by taking the finite union over
possible last words. Their predecessors belong to original $H$ strips,
so these sets are also separated from the image of the original
$E$ block.

Postcompose the map with small translations in the current $y$
coordinate by $\phi_i(p)$ on a smaller tube of the class assigned to
system $i$, cut off on the larger separated neighborhoods. For
example use time-one maps of fields $\phi_i(p)\partial_y$ with
smooth cutoffs equal to one with a margin on the inner sets. The
chart depends smoothly on $p$. Compactness gives a single allowed
size, and arbitrarily small coefficients give arbitrarily small
perturbations in any prescribed smooth neighborhood. These changes
leave $E$ unchanged. For every word in system $i$, evaluated at
final $x=0$ and sufficiently small final height, they change the
outgoing height by precisely $\phi_i$, preserving both $x$ and $z$.
Indeed all previous visits are outside the supports. This identity
holds on open neighborhoods in the endpoint and parameter data.
The same assertion holds for infinite pasts by passage to the limit.
More explicitly, a previously computed word trajectory, with only
its last point moved, solves the perturbed cross equations with
the same initial stable variables and final $x$. Uniqueness by
contraction identifies the solution. In the converse direction
undo the last displacement, taking the tube smaller and the shifts
small. All relevant final heights are in a fixed interior interval,
and intermediate return points have the strict margins of the
unchanged or slightly perturbed letters. The argument also applies
with the incoming curves of Section~\ref{rn:dist}. In particular
the derivative $a_w$ there is unchanged wherever the exact translation
formula applies. This construction requires neither disjointness
of all induced domains nor different times for coinciding words in
one system.

\paragraph{Tuning before a stage.}
Take one designated letter $h_i$ in each current system. We may
suppose, outside a null parameter set, that
$\log|\lambda_{h_i}|/\log|\mu|$ is irrational for every $i$.
Indeed the finitely many periodic trajectories of the designated
letters avoid the fixed point of $E$, as each visits $H$. A smooth
perturbation in a small neighborhood of that fixed point, fixing it,
multiplies $\mu$ by $\exp(\tau)$ and leaves all those trajectories
and their derivatives unchanged. Use the weak eigendirection in a
smooth local frame, a linear change with a cutoff, and a parameter
cutoff equal to one on the working cube. For each fixed parameter
only countably many $\tau$ are forbidden. Fubini gives an arbitrarily
small suitable $\tau$. The strict systems persist: for the smooth
families here the normalized charts depend smoothly also on this
auxiliary parameter by Proposition~\ref{box:powers}. The periodic
multipliers are intrinsic under the chart changes. Subsequent
terminal translations preserve these multipliers as well by the
bound on runs of $E$ in complete concatenations.

\paragraph{One increase in order.}
Suppose order $k-1$ is available and group the systems in bundles
of $J_k+1$. Work in their common diagonal chart, shrinking the
parameter patch when needed. Take independent small polynomial
translations of degree at most $k$ for all children of all bundles.
Their coefficients have an open ball of allowed values, with
parameter cutoff equal to one on the working cube. All order
$k-1$ coverings persist. We show that for almost every choice of
coefficients and almost every $p_0$ all bundles succeed simultaneously
in this step.

Fix $p_0$ with the irrationalities above. In place of the coefficients
use the jets of the translations at $p_0$, an invertible linear
coordinate system. For every child $i$ there is an infinite past
$\omega_i$ in that child whose graph at final $x=0$ has height
$g_i(p)$ with $j^{k-1}_{p_0} g_i=0$. This follows from activation
of the disc $x=y=0$. With the translation jets of degrees $<k$
held fixed we can keep a single such past for all choices of the top
jets. Indeed the height on that past changes by exactly the difference
of the translations near $p_0$, as just proved. Write $G_i\in L_k$
for its degree-$k$ term. In each bundle, indexed $0,\ldots,J_k$,
the vectors
\[
 G_i-G_0,\qquad J_{k-1}<i\le J_k
\]
form a basis of $L_k$ for almost every choice of the top jets.
Their determinant is a nonzero polynomial in independent translations.
The assertion used here is existence of such pasts. It is measurable:
the past spaces are compact, the jet functions continuous by
Proposition~\ref{box:same}, and a nonzero determinant can be tested
by a countable union of closed lower bounds on its absolute value.
Thus the fiberwise argument and Fubini apply without a choice of
measurable histories.

Fix a coefficient vector with this property, denoted the center of the
next calculation. Choose lower polynomials $B_0=0$,
$B_1,\ldots,B_{J_{k-1}}$ a standard basis of $J^{k-1}$, and all
remaining $B_i=0$. Then $V_i=B_i+G_i$ are affinely independent.
Use separate such lists in the different bundles.

\paragraph{A common contraction interval.}
For each list, the differences $V_i-V_j$ have symmetric convex hull
with zero in its interior. In a Euclidean norm take $c>0$ such that
every unit vector has inner product at least $c$ with some difference,
and let $C$ bound their norms. For $R$ large the translations
by these differences send the open ball of radius $R$ to sets covering
the closed ball. Indeed for $\|v\|\ge R/2$ subtract an appropriate
difference and bound the squared norm by
$\|v\|^2-2c\|v\|+C^2<R^2$; inside use zero.
By compactness this strict covering persists for the pairs of maps
\[
 v\longmapsto V_i-a_i v,\qquad 1-\chi<a_i<1
\]
with $\chi>0$ sufficiently small, since at $a_i=1$ the pairs
are precisely those translations. Fix a nonempty interval of
negative slopes with closure strictly inside $(-1,-1+\chi)$, common
to all bundles, and choose a scalar $0<\tau_0<1$ so small that
replacing $V_i$ by $\tau_0 V_i$ and $R$ by $\tau_0 R$ keeps
all value coordinates of the balls and their intermediate images
strictly inside $I$ and $|\tau_0 B_i(0)|+a_i<1$ with a uniform
margin. This is possible on the chosen closed interval. We can
use the same $\tau_0$ and interval for all bundles. These strict
conditions have a common positive tolerance for perturbations in
the order-$k$ disc argument, including all outgoing constant $z$
values in the compact range of the old letters.

\paragraph{Adjustment on a set of positive relative measure.}
For every sufficiently small $\delta>0$ choose in each $\omega_i$
a shortest nonempty suffix $w_i$ with $|a_{w_i}|\le\delta$ at
the center. By \eqref{rn:irr} prepend a bounded even power of $h_i$,
obtaining $v_i=h_i^{a}w_i$ and $m_i$ with
$\mu^{m_i}a_{v_i}$ in the chosen negative interval. In particular
$|a_{v_i}|\asymp\delta$ and $|\mu|^{-m_i}\asymp\delta$. All
comparison constants are now fixed independently of $\delta$.
Put $t=\eta\delta$, $\omega=(\tau_0 t)^{1/k}$, and $p=p_0+\omega q$.
Here $\eta>0$ is fixed sufficiently small after the preceding
choices. The estimates \eqref{rn:out} hold with this smaller
parameter scale by replacing $q$ by $\tau_0^{1/k}q$.
The outgoing heights $b_i(p)=\bar Y_{v_i}(p)$ satisfy
\[
 \left\|\big[j^{k-1}_0 b_i(p_0+\omega q)\big]/t\right\|
 \le C_\eta,\qquad
 \big[j^k_0 b_i(p_0+\omega q)\big]_{L_k}/t
       \longrightarrow \tau_0 G_i .
\]
Indeed \eqref{rn:tail} bounds the unscaled error of degree $j$
by $O(\delta(1+|\log\delta|)^j)$, and the original lower terms
vanish. In particular each center value is $O(\delta)$, so the
terminal translation formula is valid in a neighborhood for each
of these words.

Keep the top translation coefficients fixed in the jet coordinates
at $p_0$. Vary the lower coefficients about the center in a rectangle
with radii
\[
 D\,t\omega^{-j}\quad\text{in each coordinate of degree }j<k,
\]
where $D$ is a fixed sufficiently large number. In the scaled lower
jets divided by $t$ this adds exactly the corresponding independent
coordinates in $[-D,D]$. Consequently a subrectangle of fixed
positive relative volume makes all scaled lower jets as close to
$\tau_0 B_i$ as desired. Here $D$ absorbs $C_\eta$ and the targets.
The rectangle shrinks to the center. For small $\delta$ all these
variations preserve the tube identity near $p_0$, so no top term,
slope or outgoing $z$ value at $p_0$ changes. Alternatively, the
calculation on parameter neighborhoods uses the uniform estimates
of Section~\ref{rn:ren} for the compact family of small translations.
Taylor's formula gives convergence of the scaled translations to
their degree-$k$ polynomials in $C^{k+1}$ on bounded $q$-boxes,
up to the chosen lower-jet tolerance: the order $k+1$ remainder is
$O(\omega^{k+1}/t)$ by the uniform derivatives of the original
word heights. The same Taylor bound ensures the final heights
stay in the inner tube on these parameter scales.

By \eqref{rn:out}, in the new chart
$(x,y,z)=(\eta^2\delta X,tY,Z)$ the letters $E^{m_i}v_i$
have cross functions as close as desired in $C^{k+1}$ to
\[
 \big(0,\ \tau_0 V_i(q)+\mu(p_0)^{m_i}a_{v_i}(p_0)Y,\ 
                        \bar Z_{v_i}(p_0)\big)
\]
on a neighborhood of $q=0$. First choose the tolerance and $\eta$
small, then $\delta$ small. The value and spatial derivative margins
give \eqref{rn:H} and full branches. The strict pair covering gives
order $k$ activation of the target disc. The new spatial scaling
is the same for all bundles. Formula \eqref{box:dilate} applies
at the next step.

For clarity, the density argument only requires rectangles in
the \emph{lower} translation coordinates at fixed top coordinates.
In those lower spaces their side lengths are constant multiples
of $\delta^{1-j/k}$. Almost every point of any measurable set is
a density point for all axis-parallel shrinking rectangles. One
proof for bounded sets is to bound the rectangular maximal operator
by successive one-dimensional uncentered maximal operators, bounded
in $L^2$ by the Hardy--Littlewood theorem and Fubini. Approximation
in $L^2$ by continuous functions and Chebyshev's inequality gives
differentiation of indicator functions. Apply this to the complement
of success, which is measurable since the strict conditions define
open sets for fixed words and rescalings. At any center with the
rank property the subrectangles just constructed contradict density
of this complement. Fubini in the top variables, and then in $p_0$,
proves the asserted almost-everywhere step. In particular the
choices of interval, tolerances and constants may depend on the center.

\begin{proof}[Conclusion of Proposition~\ref{prop:prepare}]
Perform the tuning and translation steps at each successive order,
choosing arbitrarily small perturbations by Fubini. The strict
conclusions hold on open patches, with the rescalings and words
held fixed, including after recentering the jet at nearby parameters.
Before the next step reduce to finitely many separated compact cubes
as in Section~\ref{sec:scope}. This keeps a common chart on each
cube, with a collar for cutoffs. The original symbols and terminal
classes are retained through every step. The total measure loss
and the finitely many perturbation costs can be made arbitrarily
small. The last persistence assertion concerns fixed finite return
words and fixed smooth coordinates. Their cross maps vary continuously
in joint $C^{s+1}$ by implicit inversion on the collars. The stable
disc of $E$ has the same continuity by Proposition~\ref{box:same}.
This proves the assertion.
\end{proof}

\section{The last parameter derivative by nested returns}
\label{fin:promotion}

This section concerns a fixed smooth approximating family. It uses no
uniform control of its higher derivatives as the approximant varies.
The point of the construction is to obtain a small top derivative on
an entire compact parameter patch using only a robust covering through
the penultimate order. In the last step one needs to approximate the
zero tensor, even if the dimension of the space of top tensors is
large. A single direction and a negative weak multiplier will suffice.

\paragraph{Input.}
Let $r\ge2$ be finite, $k=r-1$, and $p$ range over a compact parameter
cube in a smooth extension. Use the coordinates of
Proposition~\ref{box:powers} for the original index-two branch $E$.
Its stable disc is $x=y=0$ and its weak multiplier satisfies
\begin{equation}\label{fin:mu}
             \mu< -1,\qquad |\mu|^2<4/3.
\end{equation}
Use a finite list $H$ of index-one branches obeying \eqref{rn:H},
with strict margins, and keep the spatial $C^1$ distance of $h(x,y)$
in \eqref{box:asymptotic} to $y$ below $1/20$. We use the word
estimates \eqref{rn:log}--\eqref{rn:comp} and the normalized matrix
bound there. Assume the following inverse covering through order $k$.

A disc $d=(a,b)$ denotes the graph $(x,y)=d(p,z)$ for all $z\in Z$.
At a parameter $p_*$ retain its $p$-jet through order $k$, with norm
\[
 |d|_* = \max_{0\le j\le k}
       \|\partial_p^j d(p_*,\cdot)\|_{C^{r-j}(Z)}.
\]
For jets sufficiently close to zero one can pull the disc back by an
infinite past of $H$, one symbol at a time. At each finite depth the
inverse image component is another crossing disc, with uniformly bounded
$|\cdot|_*$, slopes $\|\partial_z d\|<1/10$ and values in fixed
interior collars. Pullback here means taking the germ at $p_*$, so
the parameter neighborhood can decrease with depth. For the zero disc
at any chosen $p_*$ one can choose such a past $\gamma$ with every
fixed finite terminal segment admissible also for nearby parameters
and sufficiently small perturbations of the disc jet, with continued
infinite pullback and the same bounds. This last assertion follows
from strict inverse covering by retaining the finitely many strict
memberships and continuing freely. If markers are prescribed, require
the last symbols of $\gamma$ to give the prescribed marker. We need
no such prescription on the earlier part of any other past.

Write a horizontal curve as $(x,Y(p,x),Z_1(p,x))$ and
$\Gamma=(Y,Z_1)$. Its scalar residual against $d$ is
\begin{equation}\label{fin:res}
 R(\Gamma,d)(p)=Y(p,x)-b(p,Z_1(p,x)),\qquad
                   x=a(p,Z_1(p,x)).
\end{equation}
The prescribed small slopes give a unique solution locally. We work
only in the fixed center chart and retain a common horizontal cone of
slope at most $1/10$ for $H$ and $E$. In particular the images of
horizontal arcs near actual intersections are horizontal arcs.

\begin{proposition}\label{fin:promote}
Under these hypotheses, for every $e>0$ and every $p$ on the cube there
is a graph $\Gamma$ obtained by applying a finite word in $H,E$ to
the unstable graph of an infinite $H$-past, such that
\begin{equation}\label{fin:output}
 J_p^{r-1} Y(\cdot,0)=0,\qquad
                    \|\partial_p^r Y(p,0)\|<e .
\end{equation}
The terminal marker can be prescribed as above. For fixed $e$ and a
fixed smooth family the word lengths are bounded uniformly on the
cube. The final graphs have locally uniform neighborhoods of definition
in $(p,x)$ and uniform $C^{r+1}$ bounds on these neighborhoods.
One may require positive margins at all intermediate steps of the
finite word, uniformly after a finite covering of the parameter cube.
\end{proposition}

\paragraph{Proof.}
We give the details, as the order of the choices of words and parameter
scales matters. The symbol $[u]_r$ denotes $\partial_p^r u$ at the
parameter under consideration, as a symmetric tensor. In prescribing a
disc jet through $k$ we always use the polynomial representative $d^0$
in the parameter differences of degree $k$, so
$[d^0(\cdot,z)]_r=0$ at fixed $z$. This convention is applied anew after
each block. Genuine inverse images, before this truncation, are marked
explicitly. It suffices to work with smooth disc representatives, which
is preserved by all our operations.

Fix $p_0$ and the past $\gamma$ for zero there. For any admissible
disc $d^0$ and past $\beta$, let $w$ be the terminal word of length $n$.
In chronological order the cross form of $H^w$ is
\[
 x_0=A_w(\xi,y,z),\qquad (y_n,z_n)=B_w(\xi,y,z),
 \qquad \xi=x_n .
\]
Enforce $\xi=a(p,z_n)$ by contraction and write
\[
 x_0=L(y,z),\qquad
 T(y,z)=y_n-b(p,z_n)
\]
with $p$ suppressed. The full inverse image disc at depth $n$ is
$(L(\hat b(z),z),\hat b(z))$ where
$T(\hat b(z),z)=0$. Write $a_w$ for the scalar derivative of
\eqref{rn:comp}, using the incoming family $(y,z)=(u,0)$ there.
At $p$ we have, uniformly in the word,
\begin{equation}\label{fin:der}
 |T_y|\asymp |a_w|,\qquad
 \|T_z\|+\|D^2_{y,z}T\|\le C|a_w|,\qquad
 \|D_{y,z}L\|\le 1/10 .
\end{equation}
Indeed, writing $B_w=(b_w,c_w)$, the change in final $\xi$ for a
variation of $(y,z)$ has row
$(1-a_z c_{w,\xi})^{-1}a_z D_{y,z}c_w$. In the $y$ direction the
outgoing slope $\|c_{w,y}/b_{w,y}\|\le3\varepsilon$ by the slope
recursion in \eqref{rn:product}. Thus $T_y/b_{w,y}$ is bounded away
from zero, using the small slopes of the terminal disc and the
small $\xi$ derivatives of $B_w$. The full matrix bound, the
spatial logarithmic bound and the chain rule give the second estimate,
since $D^2_z d^0$ is bounded. The last follows from the small rows of
$A_w$ and the same implicit equation. All derivatives needed through
total order $r$ of $L$ are bounded by the cross estimates and the disc
norm.

For a fixed $z$, replace $\hat b(p,z)$ by its parameter Taylor
polynomial $\hat b^0$ of degree $k$. The expression
$T(\hat b^0(p,z),z)$ has zero jet through order $k$. Moreover
\begin{equation}\label{fin:limit}
 \big[T(\hat b^0(p,z),z)\big]_r =
 [R(\Gamma_\beta,d^0)]_r+o(1)+O(|d^0|_*),
 \qquad n\to\infty ,
\end{equation}
uniformly for the histories and bounded lower jets in use, with $p$
fixed at the jet center. Here $\Gamma_\beta$ is the local unstable graph.
In fact the image of the input $(\hat b^0(p,z),z)$ as a function of
$(\xi,p)$ converges through order $r$ to $\Gamma_\beta$.
To see this, compare it with the same cross output evaluated at the
initial point of the corresponding unstable orbit with prescribed
terminal $\xi$. This second input has bounded derivatives of each fixed
order by the half-line contraction of Proposition~\ref{box:same}.
Interpolate linearly between inputs and integrate $D_{y,z}B_w$.
Its derivatives through order $r$ are $O((1+n)^r Q^n)$ by
\eqref{rn:log}--\eqref{rn:comp} and the normalized matrix bounds.
The same estimates hold on the interpolation, since the free data
occupy the full box. Enforcing $\xi=a(p,z_n)$ and taking the residual
preserves convergence by implicit differentiation. For a varying target we have allowed the term
$O(|d^0|_*)$ in \eqref{fin:limit} by estimating each of the two
highest-derivative terms separately, with $|d^0|_*\to0$.
At orders through $k$ the bound of the next derivative always gives
uniform convergence. In particular
$J_p^k R(\Gamma_\beta,d^0)=0$.

Set $A=[R(\Gamma_\gamma,0)]_r$ at $p_0$. By continuity of the
unstable graphs in the past through order $r$, we can make
$[R(\Gamma_\beta,d^0)]_r$ as close as desired to $A$ by prescribing
a sufficiently long common terminal segment with $\gamma$, taking
$p$ near $p_0$ and $|d^0|_*$ small. The implicit formula
\eqref{fin:res} gives this even without equicontinuity of the highest
derivatives of $d^0$, since their norms tend to zero.
Thus, along terminal segments of $\gamma$ of length $n\to\infty$,
with the same words retained for nearby parameters and small targets,
the preceding computation gives
\begin{equation}\label{fin:bhat}
       T_y(\hat b(z),z)[\hat b(\cdot,z)]_r=-A+o(1).
\end{equation}
This holds uniformly in $z$. Here and below a limit along such words
means that for any requested error one first takes $n$ sufficiently
large at the center, then shrinks the neighborhood of $(p_0,0)$ for
that finite choice. The identity before taking the limit is just
differentiation of $T(\hat b,z)=0$ and subtraction of
\eqref{fin:limit}.

\paragraph{One preceding expanding block.}
Prepend $E^m$ to $w$, using the cross form of
\eqref{box:asymptotic}. Put
\[
 H_0(y,z)=h(L(y,z),y),\qquad
 c_n=\frac{T_y(\hat b(0),0)}{(H_0)_y(\hat b(0),0)} .
\]
The denominator is close to one and $|c_n|\asymp |a_w|\to0$.
Given either sign, choose $m$ at $(p_0,0)$ so that
\begin{equation}\label{fin:sign}
       t=\mu^m c_n\quad\text{has that sign},\qquad
                    3/5\le |t|\le4/5.
\end{equation}
This is possible for all large $n$ by \eqref{fin:mu}, using the
appropriate parity. In the estimates below $t$ always denotes this
fixed center value. Shrinking the neighborhood of $(p_0,0)$ costs
arbitrarily little in errors for each fixed $n,m$.
The exponential upper and lower bounds on $|a_w|$ imply $m\asymp n$.

Write $\zeta$ for the initial $z$ of $E^m$ and $z$ for its final $z$.
For a free $y$ in an interior neighborhood of $\hat b(0)$,
solve the mixed equations
\[
   z=C_m(L(y,z),y,\zeta),\qquad
   (x_{\rm in},y_{\rm in})=G_m(L(y,z),y,\zeta),
\]
where $C_m,G_m$ are the outgoing stable and incoming unstable
coordinates for $E^m$. The first equation is a contraction for large
$m$, giving $z=O(\rho^m)$ in all derivatives through order $r$ in
$(p,y,\zeta)$ at the jet center, for some $\rho<1$. Substitution gives
\begin{align}
 (x_{\rm in},y_{\rm in})&=\mu^{-m}
       \big(o(1),H_0(y,0)+o(1)\big),\label{fin:Dmixed}\\
 T_*(y,\zeta)&:=T(y,z(y,\zeta)),\qquad
 (T_*)_y=T_y(y,0)+O(|a_w|\rho^m).\nonumber
\end{align}
The errors inside the parentheses in \eqref{fin:Dmixed} tend to zero
exponentially with derivatives through total order $r$, after a small
increase of the exponential rate. To justify substituting $z=0$ at the
highest order, first observe that for any $Q<\lambda<1$,
\[
  \|\partial_\xi A_w\|_{C^r}\le C\lambda^n .
\]
Indeed, in the orbit equations of Section~\ref{rn:dist} use weights
$\lambda^{-(n-i)}$ at site $i$ and differentiate once in the right
boundary $\xi$. The linearized cross update has weighted norm at most
$Q/\lambda<1$, with boundary forcing of bounded weighted norm.
Differentiating a further $j\le r$ times, the terms off the highest
linearization each contain a lower derivative already differentiated
in $\xi$, and every other factor has a uniform unweighted bound.
This proves the claim by induction. Thus $L(y,z)$ can be replaced
by $A_w(0,y,z)$ in $C^r$ at cost $O(\lambda^n)$, by integration in
$\xi$ and the uniform $C^r$ bounds on the implicit final $\xi$.
The latter zero-endpoint function has a uniform $C^{r+1}$ bound, so
replacing $z(y,\zeta)$ by zero there costs $O(\rho^m)$ in $C^r$.
Undo the first replacement at $z=0$. Since $n\asymp m$, both errors
are exponential in $m$. No uniform continuity of the top derivatives
of the varying target is needed. For the second estimate use
\eqref{fin:der}. For the actual inverse disc, $y$ solves
$y=\hat b(p,z(y,\zeta))$, with bounded derivatives through total order
$r$ except possibly the pure top parameter derivative. This follows by
contraction and the inverse covering bounds through $k$. At top order
the equation gives
\[
 (1-\hat b_z z_y)[y]_r=[\hat b(\cdot,z)]_r+O(1).
\]
All terms except the two pure highest derivatives are bounded by the
mixed bounds just noted. Equations \eqref{fin:der} and
\eqref{fin:bhat} yield
$T_y(\hat b(0),0)[y]_r=-A+o(1)$.
Consequently the genuine full inverse disc $\tilde d=(\tilde a,\tilde b)$
under $H^w\circ E^m$ satisfies
\begin{equation}\label{fin:in}
 |\tilde d|_*=o(1),\qquad
 [\tilde a]_r=o(1),\qquad [\tilde b]_r=-A/t+o(1)
\end{equation}
uniformly in $\zeta$. Indeed in \eqref{fin:Dmixed} all terms other
than the linear action on $[y]_r$ are bounded by
$O((1+m)^r |\mu|^{-m})$. This is where bounded mixed derivatives
of the pulled discs, including the derivative in $z$ of the
penultimate parameter jet, are used.

\paragraph{Transport of the top discrepancy.}
Take any incoming horizontal graph $\Gamma$ meeting $\tilde d^0$ through
order $k$ in the sense of \eqref{fin:res}. Replacing $\tilde d^0$ by
$\tilde d$ preserves the lower equality. At top order the change in
the solution of $x=\tilde a(p,Z_1(p,x))$ is
$(1-\tilde a_\zeta\partial_x Z_1)^{-1}[\tilde a]_r=o(1)$.
Only first spatial derivatives of the incoming graph multiply this
term. It follows that
\[
 [R(\Gamma,\tilde d)]_r=[R(\Gamma,\tilde d^0)]_r+A/t+o(1).
\]
To compute the exact transport coefficient, translate $Y$ by a scalar
$\tau$, leaving $Z_1$ unchanged. For
$\tau=-R(\Gamma,\tilde d)$ the resulting curve intersects the genuine
preimage disc, so its image has zero residual against $d^0$. The
image residual at $\tau=0$ therefore equals $R(\Gamma,\tilde d)$
times a smooth factor whose value at the jet center is the scalar
derivative of the image residual in $\tau$ there. This follows by
integrating that derivative between the two shifts. The image is
a graph locally by the horizontal cone, and all equations are
evaluated at interior points.

In the mixed equations above impose additionally
$\zeta=Z_1(p,x_{\rm in})$, a contraction by
\eqref{fin:Dmixed}. Its solution has
$\partial_y\zeta=o(|\mu|^{-m})$. With that substitution the translation
required to match the orbit is
$\tau=y_{\rm in}-Y(p,x_{\rm in})$. Its $y$ derivative is
$\mu^{-m}((H_0)_y(\hat b(0),0)+o(1))$ at the intersection.
The derivative of the image residual $T_*$ with respect to the same
$y$ is $T_y(\hat b(0),0)+o(|a_w|)$, by the bound on $T_z$ and the
mixed equations. The ratio is $t+o(1)$. We have proved, writing
$\Gamma'$ for the image graph,
\begin{equation}\label{fin:transport}
 J^k_p R(\Gamma',d^0)=0,\qquad
 [R(\Gamma',d^0)]_r
 = A+t[R(\Gamma,\tilde d^0)]_r+o(1)
\end{equation}
whenever the incoming truncated residual at top order is bounded.
All errors can be fixed before selecting that graph. No derivative
of the graph other than its slope enters the error estimates.
The underlying $H^w$ portion has a uniform margin, as the terminal
$x$ and the incoming $(y,z)$ lie in the interior, and the intervening
coordinates have the strict cross margins. The $E^m$ portion has the
same property by its own cross equations. These observations justify
using germs of curves with arbitrarily small but positive domains at
each finite step.

\paragraph{Finite recursion.}
Fix $\epsilon_0>0$. We show inductively that for every $s\in[0,2]$
one can realize
\[
 J^k_p R(\Gamma,d^0)=0,\qquad
 \|[R(\Gamma,d^0)]_r-sA\|
 \le (4/5)^j\|A\|+\epsilon_0
\]
with a finite bound on the number of symbols after an infinite
$H$-past, for all $(p,d^0)$ sufficiently close to $(p_0,0)$.
The neighborhood may depend on $j$ and $\epsilon_0$ but is uniform
in $s$. For $j=0$ use the history with a long prescribed suffix of
$\gamma$, as proved after \eqref{fin:limit}. Suppose the result holds
at $j$. For $s\ge1$ choose the positive sign in \eqref{fin:sign},
and otherwise the negative one. Both signs can be prepared with a
single sufficiently large $n$. Put $s'=(s-1)/t\in[0,2]$. By
\eqref{fin:in} the input $(p,\tilde d^0)$ lies in the inductive
neighborhood for large $n$ and sufficiently close $(p,d^0)$.
Choose the incoming graph by induction for $s'$ and apply
\eqref{fin:transport}, with error less than $\epsilon_0/5$.
This proves the assertion at $j+1$. The last word has the required
marker, since $w$ is a terminal segment of $\gamma$. The choice of
sign is binary at each step, so the resulting list of finite words
is finite. The construction permits restricting all inverse choices
to the fixed interior margins supplied by the hypotheses.

Take $s=0$, $\epsilon_0<e/2$ and $j$ sufficiently large. For the zero
target we have \eqref{fin:output} on a neighborhood of $p_0$.
The initial $H$-graphs form a compact family in every fixed finite
order on a common collar by Proposition~\ref{box:same}. For a fixed
finite word, restricting to center orbits with the indicated margins
leaves uniform neighborhoods and bounds for the image graphs by
compactness and the implicit function theorem, since the horizontal
differential is bounded away from zero. A finite subcover of the
parameter cube finishes the proof. \hfill$\square$

\paragraph{Coordinates and parameter cutoffs.}
All the preceding arguments are unchanged if the chart for $H$ is
obtained by a fixed small diagonal rescaling $(x,y)=(aX,bY)$ of
the normalized chart of $E$, $0<a\le b$. In that case the mixed
equations of $E^m$ need only be used with final $(X,Y)$ in the
renormalized box and initial stable coordinate in $Z$. Intermediate
iterates are taken in the original chart. The function in
\eqref{fin:Dmixed} is now $b^{-1}h(aX,bY)$, still $C^1$ close to $Y$,
and the error constants may depend on the fixed scales. The resulting
graph is converted back to the original chart before applying a terminal
translation.

To check the horizontal cone across a whole $E^m$, use the power
formula \eqref{box:asymptotic} \emph{before} imposing the final
abscissa constraint $x=L(y,z)$. Denote the outgoing coordinates
in the fixed rescaling by $(X,Y)$ and write
$h_T(X,Y)=b^{-1}h(aX,bY)$. Suppressing the parameter, the incoming rows
are $X_{\rm in}=\mu^{-m}o(1)$ and
$Y_{\rm in}=\mu^{-m}(h_T(X,Y)+o(1))$ in $C^1(X,Y,\zeta)$.
For an incoming horizontal arc $(s,F(s),G(s))$, first solve
$\zeta=G(X_{\rm in})$ by contraction. After substitution the
derivatives of $X_{\rm in}$ are still $o(|\mu|^{-m})$.
The equation for the outgoing graph is
\[
 h_T(X,Y)+o(1)=\mu^m F(X_{\rm in}).
\]
The derivatives on the right are $o(1)$ by the slope bound on $F$.
Hence the outgoing height slope is bounded by
$(\|\partial_X h_T\|+o(1))/(\inf|\partial_Y h_T|-o(1))$,
and the outgoing stable slope is $o(1)$ by the last row of
\eqref{box:asymptotic}. Both fit the horizontal cone for large $m$.
For curves constructed from the original horizontal cone, intermediate
iterates stay in that cone by forward invariance. This applies to
the initial infinite $H$-past graphs when the induced letters are
words in the original branches, since one can obtain those graphs
by taking the $C^1$ limit of images of constant horizontal graphs.
No implication from an arbitrary rescaled slope to an unscaled
slope is required. For a finite list of fixed smooth rescalings all equivalences
of jet norms on a compact patch cost finite constants.

The derivative budget for the terminal shift can be arranged in the
following order. First fix the desired bound $e$ in the original
chart, then select the finite lists in the proposition, then choose
a separating spatial support of positive radius. Let $B$ be the
resulting bound on derivatives up to $r+1$ of $Y(p,0)$ on a common
neighborhood of each selected center $p_*$. On $|p-p_*|\le Ch$ the
Taylor estimate reads
\[
 \|\partial_p^i Y(p,0)\|
       \le C'(e+Bh)h^{r-i}\quad(0\le i\le r).
\]
Multiplication by a parameter cutoff at scale $h$ preserves this
bound with changed constants, where $C'$ for the term in $e$ is
independent of the finite words. Multiplication by a fixed spatial
cutoff of norm at most one does not enlarge the top term without
cutoff derivatives. Every term with at least one derivative on the
spatial cutoff gains a power of $h$. Thus $h$ can be chosen last,
even if the spatial support shrinks when $e$ decreases. A subsequent
approximation to the chosen local curves in $C^r$ can cost arbitrarily
little after these choices. Neither the order of the spatial support
choice nor that of $h$ assumes uniform high derivatives as
$e\downarrow0$.

\subsection{Passing from a frozen chart to a new normalized chart}
\label{fin:interface}
Write $E$ for the original index-two branch, $Z$ for the stable cube,
and $k=r-1$ with finite $r\ge2$.
Here is the interface with Proposition~\ref{act:cover}. Suppose that
at a smooth center family the strict order-$k$ covering of that
proposition holds for a finite induced alphabet, in a fixed smooth
chart given by diagonal rescaling of the normalized coordinates of
$E$. Assume strict \eqref{rn:H} and a positive distance of all
terminal $z$ ranges from $\partial Z$. Use a small \emph{joint}
$C^r$ neighborhood of the family, measured in the frozen chart.
All the prescribed itineraries have finite length and use actual
smooth extensions on collars of the original closed branch blocks.
For each induced letter the function sending a starting point to the
terminal $x$ and the initial $(y,z)$ has invertible derivative along
the mixed parametrization. The parametrization is its local inverse.
Compactness gives extensions to a uniform collar by the implicit
function theorem. More explicitly, on the compact embedded input
it is injective, so injectivity persists on a small neighborhood and
for sufficiently $C^1$ close maps. Otherwise a sequence of coincident
pairs has limits in the compact input, necessarily the same point,
contradicting local uniform invertibility. A finite cover by local
inverses gives a common collar in the output mixed data. Shrink the
collar so all the finitely many intermediate iterates remain in their
prescribed original extensions and keep any designated separations.
Consequently these finitely many induced cross maps vary continuously
there in $C^r$. So does the local stable disc of $E$, by the half-line proof of
Proposition~\ref{box:same}. More explicitly the fixed point and
each derivative through order $r$ vary uniformly by the contraction
inverse and the differentiated equations, since the finite list of
coefficients converges with these derivatives on compact collars.
Consequently the stable disc itself satisfies the strict starting
conditions of Proposition~\ref{act:cover}. The full inverse covering
holds in frozen coordinates for all sufficiently close targets there.

For each smooth approximant in this neighborhood take its own
normalized chart, with the same diagonal scaling. The change between
the two charts can be made arbitrarily small in spatial $C^1$,
uniformly on the patch. Indeed the stable and unstable graphs vary
in spatial $C^2$, and the series for $P$ in Proposition~\ref{box:powers}
converges uniformly with its first spatial derivative on this
neighborhood, by the strict rate gap and uniform $C^2$ bounds.
The fixed diagonal factors are harmless. It follows that the induced
branches have the same strict spatial bounds, after a possible small
relaxation inside \eqref{rn:H}, since the mixed inversion in the new
chart uses only the $C^1$ continuity just proved at this step. No $C^r$ proximity of these two
normalizations is asserted.

For precision about domains, choose an old intermediate stable cube
$(1-\eta)Z$ containing all terminal $z$ ranges strictly in its
interior, and take $(1-2\eta)Z$ in the new chart still containing
those ranges with room to spare. Use sufficiently small $\eta$ and
then sufficiently close charts. A new small target over the latter
cube can first be extended in $z$ to a collar of $Z$ as a small jet
in the norm $|\cdot|_*$. One elementary extension at a face is a
linear combination of reflections $f(-j t)$ across $t=0$ for outward
$t>0$, $j=1,\ldots,r+1$, choosing weights with moments
$\sum_j c_j(-j)^i=1$ for $0\le i\le r$. The Vandermonde system is
invertible. Take $\eta$ small so these reflections remain inside
the cube and work successively in the different coordinates.
Only the specified finite differentiability is needed for this
extension. In the new coordinates the zero target is the stable
disc on the whole collar. Reexpress the extended target over old
$Z$ by solving for the old stable variable. It is close in the
required norms to the old expression of the stable disc, since for
this fixed smooth approximant both chart changes have bounded
derivatives of all required orders and the graph change is uniformly
invertible. Pure top parameter derivatives are irrelevant here, since
a spatial differentiation cannot differentiate the parameter.
Apply inverse covering in the frozen chart and restrict the resulting
discs in the new chart to $(1-2\eta)Z$. They are crossing discs there
by $C^1$ closeness of the chart changes, with uniform mixed bounds
by implicit differentiation. Their images still satisfy the exact
matching equations since each outgoing $z$ is strictly inside the
smaller cube. In the other two coordinates all intermediate disc
values have the fixed interior margins of Proposition~\ref{act:cover}.
The construction is therefore independent of the extension on every
used image. Equivalently one can work with the same smaller stable
cube throughout the promotion proof. The mixed equations of $E^m$
still apply since its outgoing $z$ tends uniformly to zero.
Finite terminal choices are stable by strictness and continuity.
This supplies the inverse covering assumed in Proposition~\ref{fin:promote}
for every fixed smooth approximant, with constants allowed to depend
on it. In this application each finite inverse image on the smaller
cube is smooth for a smooth target, by implicit inversion of the
matching equations on the original smooth germs there.

When the parameter dimension is zero the order-zero covering directly
gives equality of the scalar residual at each atom. No promotion or
change to a moving jet chart is then necessary. The same domain
argument for an initial order-zero activation with parameters uses
$C^1$ discs, the ungrouped order-zero estimate in
Section~\ref{act:section}, and spatial $C^2$ control for any
normalization. In the finite positive-dimensional application
$k=r-1\ge1$ throughout this change of charts.

\section{Closing the itinerary at a dissipative saddle}\label{sec:close}

We follow Berger's strategy of using flatness at one parameter
to create sinks on a whole parameter neighborhood
\cite[\S\S3--4]{Be16}. In \cite[Propositions~3.4 and~3.5]{Be17}
Berger first creates persistent tangencies and then unfolds them.
Here we use the jet estimate \eqref{cl:jets} to solve the closing
and critical point equations simultaneously. To make independent
perturbations on overlapping parameter cells, we assign distinct
terminal itineraries to their colors. These itineraries play the
role of the distinct sources in \cite[Proposition~3.6]{Be17}.
The argument applies both to
the smooth tests of order $r$ and to the genuinely finite tests of
order $r$, where throughout this section $2\le r<\infty$.
Fix a smooth local family on a parameter cube with room for
extensions. Coordinates without additional dilations will be those
of Proposition~\ref{box:powers}. The index-two branch is denoted by
$E$. For dimension-zero
parameters only the value estimates below are needed.

\begin{proposition}[One sink over a whole cube]\label{prop:close}
Assume the configuration of Section~\ref{sec:model}. On a compact
parameter cube of dimension $d$ suppose that for each of $2^d$
disjoint classes of original $H$ suffixes of a common length,
as in Section~\ref{sec:ind}, and every $e>0$ the following condition holds.
Here $e$ is a derivative tolerance, while $e(K,O)$ denotes the
one-sided excess of Section~\ref{sec:scope}.
At each parameter $p_*$ there is an incoming horizontal arc
$(x,Y(p,x),Z(p,x))$ at the stable disc of $E$, with
\begin{equation}\label{cl:jets}
 j^{r-1}_{p_*}Y(\cdot,0)=0,\qquad
 \|\partial_p^r Y(p_*,0)\|<e .
\end{equation}
It is the graph of an infinite past of one prepared index-one system,
possibly followed by a finite itinerary of its letters and $E$,
ending in the indicated terminal class. Use the local uniformity of
Proposition~\ref{fin:promote}: for fixed $e$ there are finitely many
systems and finite continuations with positive margins and uniform
neighborhoods and $C^{r+1}$ bounds on the arcs. For an exact order-$r$
activation these bounds follow directly from the past graph estimates.
Then, for every $\xi>0$, an arbitrarily small joint $C^r$ perturbation,
smooth where the family was smooth, produces a sink satisfying
$e(K(f_p),O)<\xi$ simultaneously on the cube. It can be supported
over any given parameter neighborhood of the cube. The same holds
for a point parameter with one terminal class and just $Y(0)=0$.
\end{proposition}

\begin{proof}
We construct at least one sink at each parameter. Different cells
of the parameter cube may use different orbits.
\paragraph{Finite approach from $Q_*$.}
For any prescribed small tolerance we can approximate each of these
arcs through order $r$ locally in $(p,x)$ by a finite image of
$R(\{v=0\})$, with a visit to a prescribed list of cylinders of the
original horseshoe. Here and below arcs at the end of a word are
parametrized by their final $x$. To see this, first concatenate every
original $H$ word of length $2b+1$, for a large fixed $b$, as a
tour. At the middle of any such word the orbit is $O(\theta^b)$
from every bi-infinite coded point with that central word, uniformly
for some $\theta<1$. This follows by the contraction comparison in
Proposition~\ref{box:same} using $b$ common updates. Choose $b$
so that these points give excess less than $\xi/2$ on the whole
cube. This estimate uses no conditions on the rest of the itinerary.

After the tour one must enter the possibly very small box of the
chosen system. By order-zero activation for the original branches
there is an original $H$-past at $p_*$ with height zero at $x=0$.
Append a long suffix of it to the tour. The output of the horizontal
arc is arbitrarily close there to that past graph by the same
contraction with a graph as incoming boundary. In a box
$(x,y)=(aX,b'Y)$ with $a\le b'$ its height at zero can thus be
made less than $b'/4$ in original coordinates, and its horizontal
slope in $y$ on $|x|\le a$ is less than $1/10$ by the original cones.
It has stable height in the interior, and the rescaled slope remains
small. The crossing persists on a neighborhood, also for the arcs
$R(\{v=\mathrm{constant}\})$ with $v$ small. The original crossed
$H$ words act on such graphs by the endpoint contraction, so the
whole interval of terminal abscissae required here is covered.
Next append a long suffix of the required induced past. Its output
converges through order $r$ to the desired unstable graph. Indeed the
finite and half-infinite endpoint equations agree except at the initial
boundary, and the weighted comparison at the end of the proof of
Proposition~\ref{act:cover} applies also with the final $x$ free as
an extra parameter. Any fixed finite continuation preserves this
approximation on a smaller neighborhood by the horizontal cone and
implicit inversion. For fixed $e$, the choices of entry words can be
made from a finite list by compactness, independently of the required
final accuracy. The approximation by suffixes is uniform on smaller
neighborhoods by the bounds on the letters and the margins. Thus
these neighborhoods can be fixed before taking the long suffixes.
In dimension zero use just the original order-zero system.

In particular the resulting finite transition from the second cube's
exit is written
\[
  (U(p,x,v),v)\ \longmapsto\ (x,Y(p,x,v),Z(p,x,v))
\]
with $U$ in the interior of the exit strip of $R$. For this paragraph
and the next we reuse $Y,Z$ for the finite approximants. Following
this transition, allow a terminal change $Y\mapsto Y+s$. We first
solve for a smooth scalar $s=s(p)$ on a small parameter neighborhood
so as to obtain a sink. The change can be made arbitrarily close in
$C^r$ to $-Y(p,0,0)$.

\paragraph{The transition through $E$.}
Use $n$ iterates of $E$ followed by $T$. Prescribe
$(t,w)=(x_{\rm out},h_p(x_{\rm out},y_{\rm out}))$ at the exit
from $E$, near the model value $(-.55,.2)$. In the mixed equations
of $E^n$ solve
\[
 x=X_{E^n}(t,y_{\rm out}, Z(p,x,v))
\]
by contraction. Write $U_n=U(p,x,v)$ and let
\[
 S_n=Y_{E^n}(t,y_{\rm out},Z(p,x,v))-Y(p,x,v)
\]
be the necessary terminal shift. Let $(A_n,B_n)$ denote the output
of $T$ at the resulting exit, in the coordinates of $Q_*$. Suppress
$p$ in these functions of $(t,w,v)$. Proposition~\ref{box:powers}
gives in every fixed smooth norm, for this fixed finite transition,
\begin{align}
 U_n&=U(p,0,v)+o(1),\qquad (A_n,B_n)=(A,B)(p,t,w)+o(1),
       \label{cl:limit}\\
 \mu_p^n\big(S_n+Y(p,0,v)\big)&=w+o(1),\nonumber
\end{align}
where $(A,B)$ is $T$ restricted to $z=0$ in $(t,w)$ coordinates.
In the last line use $\mu_p^n x=o(1)$ and the mean value formula.
The mixed formulas give a smooth local inverse to the map from
$(U,s)$ to $(t,w)$ for fixed $v$: starting at these computed
$(U_n,S_n)$ recovers the prescribed exit. Its derivative is invertible
since the composition is the identity in two dimensions.

\paragraph{Return and critical equation.}
Write the cross form of $j$ local steps at $Q_*$ as
\[
 u_{\rm in}=P_j(u_{\rm out},v_{\rm in}),\qquad
 v_{\rm out}=L_j(u_{\rm out},v_{\rm in}).
\]
There are numbers $a_0<1$, $b_0<1$ and $l>1$ with $lb_0<1$,
such that in each fixed smooth norm
\begin{equation}\label{cl:Q}
 P_j=O(a_0^j),\quad L_j=O(b_0^j),\qquad
 |(P_{j,u})^{-1}|\le l^j .
\end{equation}
Indeed after straightening the two invariant planes the one-step
inverse unstable row vanishes at $u_{\rm out}=0$ and the stable
row at $v_{\rm in}=0$. Factoring and using the product estimate
in \eqref{box:decay} gives the first two bounds, for instance with
$a_0=.4$, $b_0=.01$. For the last, $1/P_{j,u}$ is the derivative
of the final unstable coordinate in the initial unstable coordinate
at fixed initial stable coordinate, bounded by the norm of the
full derivative, at most $5^j$ by the local model. Thus $l=5$ works.

Use $d_0$ for the differential in $(t,w)$ with $v$ held fixed.
In all cross expressions below the arguments of $P_j,L_j$ are
$(U_n,B_n)$. Solve the following equations for $(t,w,v)$:
\begin{align}
 A_n-P_j&=0,\qquad v-L_j=0,\label{cl:solve}\\
 \det\begin{pmatrix}
  d_0 A_n-P_{j,v}\,d_0 B_n\\
  \mu_p^n d_0 S_n
 \end{pmatrix}&=0 .\nonumber
\end{align}
The first row inside the determinant keeps the \emph{desired}
outgoing unstable coordinate fixed in $P_j$. As $n$ and $j$ tend
to infinity the equations converge smoothly to
$A=0$, $v=0$, $A_t=0$, by \eqref{cl:limit}--\eqref{cl:Q}.
These equations have a nondegenerate solution by the fold of
Section~\ref{sec:model}. The implicit function theorem supplies
solutions depending smoothly on $p$. More precisely first take $n$
large with the $j=\infty$ equations $P_j=L_j=0$, then $j$ sufficiently
large at fixed $n$. On compact subpatches the solutions converge in
$C^r$ in these successive limits. The resulting $s=S_n$ is as close
in $C^r$ to $-Y(p,0,0)$ as desired.

To check attraction let the derivative from $(U,v)$ to the input of
the local saddle, with the shift held fixed, be
$\left(\begin{smallmatrix}\alpha&\beta\\ \gamma&\Delta\end{smallmatrix}\right)$.
For fixed $n$ all entries are bounded independently of large $j$.
The determinant condition says $\alpha-P_{j,v}\gamma=0$, since
the variation of $U$ at fixed $v,s$ spans the kernel of $d_0 S_n$.
Differentiating the cross equations at $Q_*$ now gives the entire
return derivative as
\[
 \begin{pmatrix}
  0 & C_j\\
  L_{j,v}\gamma & L_{j,u}C_j+L_{j,v}\Delta
 \end{pmatrix},
 \qquad C_j=(P_{j,u})^{-1}(\beta-P_{j,v}\Delta).
\]
The upper right and lower left blocks are $O(l^j)$ and $O(b_0^j)$, respectively,
and the lower right block is $O((lb_0)^j)$. In the norm
$\max\{|du|,(l/b_0)^{j/2}\|dv\|\}$ the matrix tends to zero.
Thus the periodic orbit is a hyperbolic sink, even if its least
period divides the chosen return time.

\paragraph{Spatial supports and gluing.}
We specify the choices to ensure that the separate scalar solutions
really are realized together. First choose $e$ small. For this fixed
$e$ all internal runs of $E$ before the terminal shift are bounded,
independently of the lengths of the approximating suffixes. This
uses the finite lists in the statement, and that each induced
letter ends with $H$. Choose the terminal neighborhoods as in
Section~\ref{sec:ind} using a longer run length. They separate the
$2^d$ classes and miss every intermediate output before the shift.
They miss every subsequent output as well: images of $E$ and $R$
are separated from images of $H$, and $T$ and the local saddle
output in the other cube. The final point before the shift and
its shifted position can be kept in the inner tube, since the
unstable coordinates there tend to zero with the patch radius and
the approximation errors. All statements apply on neighborhoods
of the points so the derivative calculation is unchanged.

Use a grid of mesh $h_0$ on the parameter cube. Color its cells by
the parities of their integer indices. Slightly enlarged cells of
the same color are disjoint, and the enlargements can be kept in
the given parameter neighborhood. Take a center $p_*$ in each
closed cell and an arc of its color. Meshes may divide the side of
the cube exactly. The positive uniform neighborhoods in the hypothesis
allow the entire enlarged cell for small mesh. By Taylor's formula
the original arc has
\[
 \|\partial_p^iY(p,0)\|\le C(e+B h_0) h_0^{r-i}
 \quad (0\le i\le r)
\]
there, with $B$ a bound on the derivatives through $r+1$ for the
fixed $e$. After the mesh is fixed take the finite approximations
and the two return times so that the errors through order $r$
are less than $e h_0^r$. Multiply each shift by a parameter cutoff
equal to one on the cell with support in the enlargement and
derivatives of order $i$ bounded by $C_i h_0^{-i}$. Implement
it by a cut-off translation on its spatial class, equal to a
translation on the inner tube, and postcompose the original map.
Disjointness holds in parameter and space together. At any parameter
belonging to several closed cells, the orbits obtained in those cells
avoid all shifts except their own.

For precision about smallness, the scalar shifts after the parameter
cutoffs have derivative bounds $C'(e+Bh_0)h_0^{r-i}$. The term
in the joint norm involving their pure $r$-th derivative times an
undifferentiated spatial cutoff has coefficient bounded independently
of the support size, by the first derivatives of the fixed chart
change and the bound one on the cutoff. Every term differentiating
a spatial cutoff, including its parameter dependence, costs a fixed
constant after $e$ is fixed, times a positive power of $h_0$.
This follows directly by using, in the chart, the map adding the
cutoff times the scalar displacement to $y$, extended by identity.
It is a diffeomorphism for small mesh by $C^1$ smallness. The
chain rule on returning to the original coordinates and composing
with the original map gives the same bounds, with the undifferentiated
chart terms tending to zero by uniform continuity. Thus first $e$
and then $h_0$ give any prescribed joint $C^r$ cost. The point case
needs only arbitrarily accurate finite approximation and large
return times with fixed supports. Finally the original tour satisfies
the required excess for the continued horseshoe, by its uniform
cylinder estimate, or by retaining half the tolerance for continuity
under the perturbation.
\end{proof}

\section{Proof of the family statement}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:target}]
Use the same spatial $C^2$ conditions of Section~\ref{sec:model} at
every regularity. At the initial step the strict covering for each
pair can be checked directly, with no smallness threshold depending
on the eventual jet order or the parameter dimension. In fact for
discs with $|\nu(0)|\le .4$, $|\xi(0)|\le .8$ and slope at most
$.002$, choose the closer of the two offsets $\pm .18$. In the affine
model the inverse height has modulus at most
$(.22+.002\cdot .60000001)/.6<.37$, the inverse abscissa at most
$.46+10^{-7}$, and the inverse slope at most $.002\cdot10^{-8}/.6$.
The strict estimates persist by the order-zero matching equations.
All further smallness requirements are met by choices within the
given family neighborhood. The notation $d$ here denotes the
parameter dimension, independently of the size $m-2$ of the stable
block. For a disconnected parameter manifold we can work separately
on its finitely many components.

Fix a family and a joint neighborhood. At finite regularity take
$s=r$. In the smooth case choose a finite $s\ge2$ sufficiently
large that small joint $C^s$ perturbations on the compact support,
if smooth, stay in the neighborhood. At finite order first smooth
the local data as in Section~\ref{sec:scope}. Fix a test size
$\xi>0$. Work on finitely many disjoint parameter cubes, with room
for cutoffs, missing measure less than $\xi/3$. In positive parameter
dimension, apply Proposition~\ref{prop:prepare} at order $s$ with
$N=2^d$, keeping the total additional loss less than $\xi/3$.
Take finitely many disjoint smaller closed cubes of success with
collars, with additional loss less than $\xi/3$, as in
Section~\ref{sec:scope}. Each has a fixed collection of systems
and a fixed spatial rescaling of the smooth normalized chart.
For each center of each color the order-$s$ jet of the incoming
height at $x=0$ vanishes by \eqref{act:hit}, also after undoing the
diagonal scalings and the affine parameter changes. Uniform graph
bounds follow from Proposition~\ref{box:same}. Proposition~\ref{prop:close}
with the finite test order $s$ now gives the required sink
simultaneously on these cubes by smooth local perturbations arbitrarily
small through order $s$. For point parameters use its order-zero
alternative separately at each point. The finite-test lemma proves
the almost-everywhere conclusion in both regularities.

For finite $r$ and any nonempty open parameter set choose a closed
cube with interior and a collar therein. Starting in any given
family neighborhood, make the local data smooth and use
Proposition~\ref{prop:prepare} at order $r-1$ with $2^d$ systems.
Retain one success cube $C$ with interior and collar in the given
set, choosing the allowed measure loss smaller than the original
cube's measure. The strict disc construction at order $r-1$ has
a joint $C^r$ family neighborhood $\mathcal N$ in the given one,
as explained in Section~\ref{fin:interface}. In particular $C$
and $\mathcal N$ are now fixed independently of the sink test size.

Given any family in $\mathcal N$, approximate it arbitrarily closely
there by one locally smooth on the configuration. In its own normalized
chart, Section~\ref{fin:interface} gives all hypotheses of the
penultimate-order inverse covering for each of the $2^d$ systems.
The strict gap $1<|\mu|<1.1$ implies \eqref{fin:mu}, and each
system retains its marked ending. Proposition~\ref{fin:promote}
gives \eqref{cl:jets} with the required uniformity on $C$ for every
$e>0$. In undoing fixed scales or changing parameter charts one can
first require a smaller error, since all the lower derivatives
vanish. Thus Proposition~\ref{prop:close} gives the simultaneous
sink test on $C$ arbitrarily close to this approximant for every
$\xi>0$. This proves density in $\mathcal N$. For isolated parameter
points the almost-everywhere conclusion already suffices. Apply
Lemma~\ref{lem:tests} and intersect the two residual sets.
\end{proof}

\section{Persistent homoclinic tangencies}\label{sec:tangencies}

We prove Theorem~\ref{th:tangencies}. The saddle is the same $Q_*$
used to close the sinks. This time the excursion starts on its
unstable manifold and ends exactly on its stable manifold.
The parameter correction has to solve a critical-value equation
along an entire arc. We use the free exit coordinates of
Section~\ref{sec:close} to solve this equation before applying
any cutoffs.

\begin{lemma}[Simultaneous contacts on parameter cubes]\label{lem:localcontacts}
Let $F$ be any smooth family with values in $\mathcal U^\infty$.
Fix a closed cube $C$ in an interior parameter chart, an open
collar $W$ of $C$, a finite order $s\ge2$, an integer $n\ge1$
and $\epsilon>0$. There is an arbitrarily small joint $C^s$
perturbation, smooth and supported over $W$, for which the conclusion
on the $n$ contacts holds on the interiors of finitely many closed
subcubes of $C$ missing measure less than $\epsilon$ in $C$.
One can also prescribe that the $\epsilon$-neighborhood of each
homoclinic orbit contain the continued horseshoe $K(f_p)$.
For a parameter atom take $C$ to be that point.
\end{lemma}

\begin{proof}
\textit{Preparation.}
In parameter dimension $d>0$ apply Proposition~\ref{prop:prepare}
at order $s$ with $n2^d$ systems. Index their disjoint terminal
classes by $(i,c)$, with $1\le i\le n$ and $c\in\{0,1\}^d$.
Retain finitely many closed cubes with mutually disjoint collars of
success as in Section~\ref{sec:scope}, with total measure loss less
than $\epsilon$ including preparation. All changes can be supported
over $W$. On each retained cube the systems, charts and suffix
classes are fixed. At each center $p_*$ and for each class there
is a horizontal unstable graph whose height $Y^\infty$ in the
original normalized chart satisfies
\[
 j^s_{p_*}Y^\infty(\cdot,0)=0
\]
by \eqref{act:hit}. These graphs have uniform $C^{s+1}$ bounds on
common collars by Proposition~\ref{box:same}. At an atom, prescribe
$n$ different words of a common length $l$ on the two pairs
$\alpha,\beta$, with $2^l\ge n$. The order-zero inverse rule works
for either pair at each step. Pull back through the prescribed pairs
from the last to the first, and continue indefinitely. This yields
$n$ marked pasts with $Y^\infty(0)=0$.

For each selected graph use the finite approach in the proof of
Proposition~\ref{prop:close}, starting on $R(\{v=0\})$ and retaining
the prescribed suffix. We may include the tour there with tolerance
$\epsilon/2$. In particular the finite height $Y(p,x,0)$ approximates
$Y^\infty(p,x)$ arbitrarily well through order $s$ on a common
smaller patch. Indeed the entry word needs only to cross the fixed
rescaled box. One then lengthens the suffix of the chosen past,
so the weighted estimate for the final graph applies without
shrinking the patch. We first calculate the correction for a fixed
such finite approach.

\paragraph{The critical value at fixed displacement.}
Use the notation of \eqref{cl:limit}, writing $m$ for the final
number of iterates of $E$. Fix $v=0$ at the exit from the saddle
cube. This entire exit arc is in $W^u(Q_*)$, by the backward
contraction on the straightened unstable axis. Set
\[
 D_m(p,t,w)=\mu_p^m\big(S_m(p,t,w,0)+Y(p,0,0)\big).
\]
In every fixed smooth norm, $D_m\to w$ and
$A_m(p,t,w,0)\to A(p,t,w)$. Near the model fold solve
$D_m=\sigma$ for $w=W_m(p,t,\sigma)$, since $\partial_wD_m\to1$.
Then
\[
 a_m(p,t,\sigma)=A_m(p,t,W_m(p,t,\sigma),0)
       \longrightarrow A(p,t,\sigma)
\]
with all fixed derivatives. At the limiting critical zero,
$A=A_t=0$ and $A_\sigma A_{tt}\ne0$ by Section~\ref{sec:model}.
The determinant of $D_{(t,\sigma)}(A,A_t)$ there is
$-A_\sigma A_{tt}$. Thus for all large $m$ there are smooth
$t_m(p),\sigma_m(p)$ on the compact subpatch solving
\[
 a_m=\partial_t a_m=0,\qquad \partial_t^2 a_m\ne0 .
\]
The solutions converge smoothly to the limiting ones, by implicit
inversion on the common fold neighborhood. Implement the central
displacement
\begin{equation}\label{eq:tangentshift}
 s_m(p)=-Y(p,0,0)+\mu_p^{-m}\sigma_m(p).
\end{equation}
It converges to $-Y(p,0,0)$ in $C^s$, since differentiating
$\mu_p^{-m}$ through this fixed order costs at most a polynomial
in $m$ times a uniformly exponentially small factor.

For fixed $p$ the level $\sigma=\sigma_m(p)$ keeps the displacement
constant as $t$ varies. The transformation $(t,w)\mapsto(U_m,S_m)$
at $v=0$ is locally invertible by the inverse identity proved after
\eqref{cl:limit}. Hence $U_m$ has nonzero derivative along this
parametrized level. Its image under the excursion is a regular arc
of $W^u(Q_*)$ on which the defining coordinate $u$ of the local
stable hypersurface is exactly $a_m(p,t,\sigma_m(p))$. The double
zero is therefore a quadratic homoclinic tangency. The first stable
component is near $.4$, away from $Q_*$. Its forward orbit stays
on the local stable disc and tends to $Q_*$. The formulas give the
smooth tangency point on the whole parameter patch.

\paragraph{Simultaneous realization.}
Before choosing a parameter mesh, fix the spatial supports of all the
terminal classes as in Sections~\ref{sec:ind} and~\ref{sec:close}.
The lengths of runs of $E$ before the displacement are bounded
independently of the approximating suffix lengths. A sufficiently
thin tube about the stable disc of $E$ forces a longer run.
The last $l$ original $H$ symbols separate the classes in this tube.
Consequently every earlier visit misses all supports. All subsequent
images of $E$ miss them by image separation, and the output of $T$
and the two infinite saddle tails lie in the other cube. The same
separation holds for the arc germs.

Use the grid of mesh $h$ and the parity colors of
Section~\ref{sec:close}. At the center of each cell of color $c$
use all $n$ graphs of classes $(i,c)$. On a slightly enlarged cell,
Taylor's formula gives
\[
 \|\partial_p^j Y^\infty(p,0)\|\le C_0h^{s+1-j},
 \qquad 0\le j\le s .
\]
After fixing $h$, take the finite-approach error and then the
correction error in \eqref{eq:tangentshift} smaller than $h^{s+1}$
in $C^s$. The displaced and undisplaced endpoints are in the inner
tube for small $h$ and sufficiently accurate approximations.
Multiply each displacement by a parameter cutoff equal to one on a
neighborhood of the closed cell, supported in its enlargement.
Derivatives of order $j$ cost $O(h^{-j})$, so the resulting change
is $O(h)$ in joint $C^s$ including the fixed spatial cutoffs and
coordinate changes. Enlargements of one color are disjoint, while
different classes have disjoint spatial supports. The estimate is
independent of the number of cells. At an atom take arbitrarily
accurate finite approximations and then large $m$ with the spatial
supports fixed.

Finally each marked orbit passes through $R$ exactly once, makes its
prescribed excursion in the first cube and passes through $T$ exactly
once. Its two remaining tails use only the local saddle branch.
The original input strips are disjoint. Thus the last $l$ symbols
of type $H$ immediately before the final run of $E$ are intrinsic
to the orbit, even up to time translation. Different classes give
different orbits. The cylinder estimate for the tour survives as
in Proposition~\ref{prop:close}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tangencies}]
Fix $n$. The saddle is sectionally dissipative by the exterior-square
estimate in the proof of Remark~\ref{rem:common} below.
By Section~\ref{sec:scope} the space of smooth families with values
in $\mathcal U^\infty$ admits a compatible complete metric $d_*$,
being a $G_\delta$ in a completely metrizable space.
About any given family $F_0$ choose a closed metric ball of radius
$\eta>0$ contained in the prescribed neighborhood. Normalize parameter
measure to one, with the empty case immediate.

Start with $L_0=\varnothing$. At step $j\ge1$, in the open remainder
$P\setminus L_{j-1}$ take finitely many closed interior cubes with
mutually disjoint collars there, missing measure less than $2^{-j-1}$
in that remainder. This uses inner regularity and the cube selection
in Section~\ref{sec:scope}. Apply Lemma~\ref{lem:localcontacts}
with total additional loss less than $2^{-j-1}$. Take the finite
order for this step high enough and the changes small enough that
\[
 d_*(F_j,F_{j-1})<2^{-j-1}\eta .
\]
This is possible because a basic smooth neighborhood tests only
finitely many derivatives. Adjoin all the new closed success cells
to $L_{j-1}$ to obtain $L_j$. Then $F_j=F_{j-1}$ over $L_{j-1}$
and the complement of $L_j$ has measure less than $2^{-j}$.

The sequence converges to a smooth family in the specified ball.
On each success cell interior the limit agrees exactly with its
finite-stage family on that open parameter set. Thus the smooth
tangencies persist there. These interiors have open union of full
measure, since the countable collection of cell faces is null.
An isolated parameter is itself an open cell, and all such atoms
can be treated at once. All perturbations in positive dimension
can be supported away from the parameter boundary at each finite
stage, so all boundary jets are preserved in the limit.
\end{proof}

\section{The common neighborhood and exterior connections}\label{sec:surgery}

\begin{proof}[Proof of Remark~\ref{rem:common}, local assertions]
Choose a closed coordinate ball $D\subset\operatorname{int}M$ and
realize Section~\ref{sec:model} in its interior. Write $B$ for the
union of the finitely many disjoint closed input blocks enlarged
by small collars. Fix the spatial $C^2$ conditions there, so that
also $f(B)\subset\operatorname{int}D$. They define $\mathcal U^2$
in $\operatorname{Diff}^2(M)$. The smooth model supported in
$\operatorname{int}D$ belongs to every indicated intersection.
No condition on $f$ outside $B$ beyond being a diffeomorphism enters
the construction. The estimates requiring higher derivatives in
Sections~\ref{rn:dist}--\ref{sec:tangencies} allow constants depending
on the individual smooth family or local smooth approximation.
Thus the same $\mathcal U^2$ works for both theorems in every
indicated regularity, independently of $P$.

On the saddle branch, $Q_*$ is the hyperbolic continuation of the
origin, unique there by Proposition~\ref{box:same}. In the Euclidean
metric of this chart the two largest singular values at the model
are $4$ and $10^{-3}$. Thus
\[
 \left\|\bigwedge\nolimits^2 Df(Q_*)\right\|
     =4\cdot10^{-3}<1
\]
at the model. The strict inequality persists throughout the chosen
neighborhood, by making the initial bounds small once. It implies
contraction on every tangent two-plane and, in particular, that
every product of two multipliers counted at different positions
has modulus less than one. The local invariant manifolds depend
smoothly on parameters of a smooth family by the half-line
equations of Proposition~\ref{box:same}.
\end{proof}

Here is a precise surgery that proves the remaining assertion.
For $x$ in a hyperbolic set, $W^s_{\rm loc}(x)$ and $W^u_{\rm loc}(x)$
denote small stable and unstable discs tracking the orbit of $x$
in forward and backward time, respectively.

\begin{proposition}[Exterior connections]\label{prop:surgery}
Let $f\in\mathcal U^r$ and let $\Lambda\subset\operatorname{int}M
\setminus D$ be a compact invariant hyperbolic set of saddle type.
Let $V$ be the component of $\operatorname{int}M\setminus\Lambda$
containing $D$. Suppose that for some $x_s,x_u\in\Lambda$ there are
arbitrarily small local stable and unstable discs at $x_s$ and $x_u$,
respectively, each meeting $V$. There exists $g\in\mathcal U^r$
equal to $f$ near $B$ and near $\Lambda$ such that
\[
 W^u_g(Q_*)\cap W^s_g(x_s)\ne\varnothing,\qquad
 W^u_g(x_u)\cap W^s_g(Q_*)\ne\varnothing .
\]
If $\Lambda$ has unstable dimension one, both intersections can be
made transverse. In particular this gives a homoclinic relation
with an exterior index-one periodic saddle in the same interior
component, taking $\Lambda$ to be its orbit.
\end{proposition}

\begin{proof}
The component $V$ is invariant since $f(\Lambda)=\Lambda$ and
$f(Q_*)=Q_*$. In the second cube choose a point $a$ on the unstable
axis near $(-.65,0)$ and $b$ on the stable disc near $(0,-.4e_1)$
in the straightened chart. We have
\[
 a\notin B,\qquad b\notin f(B),\qquad
 f^{-j}(a)\in\operatorname{int} B\ (j\ge1),\qquad
 f^{j}(b)\in\operatorname{int} B\ (j\ge0).
\]
Indeed at the model the saddle input has $|u|\le1/4$ and the
exit strip lies near $u=.65$. In the images the saddle has
$\|v\|\le10^{-3}$ and the transition has $v_1$ near $.4$.
All the separations have strict margins. The two tails use the
local saddle branch throughout by invariance of its local graphs.
Choose $b$ off the orbit of $a$.

Take $s\in W^s_{\rm loc}(x_s)\cap V$ and
$u\in W^u_{\rm loc}(x_u)\cap V$ on discs so small that the entire
forward tail of $s$ and backward tail of $u$ stay outside $D$.
This is possible since $\Lambda$ is compact and disjoint from $D$.
Take $s,u$ on distinct orbits avoiding those of $a,b$. Each choice
excludes only countably many points from a relatively open piece of
a positive-dimensional disc. Neither $s$ nor $u$ can be periodic,
since each is outside $\Lambda$ and approaches it in one time
direction. Set
\[
 C=\{f^j(s):j\ge1\}\ \cup\ \{f^{-j}(u):j\ge0\},\qquad
 O=V\setminus\big(f(B)\cup C\big).
\]
The four points $f(a),s,f(u),b$ are distinct and in $O$.
In particular $f(a)$ and $f(u)$ are outside $f(B)$ by injectivity.
The set $C$ is closed and locally finite relative to $V$, since its
accumulation points lie in $\Lambda$.

The open set $O$ is path connected. Each component of $f(B)$ is
an embedded closed box with a slightly larger collar in $V$, the
collars pairwise disjoint. A path through such a box can be rerouted
from first entry to last exit within its connected surrounding shell.
After avoiding these boxes, a compact path encounters only finitely
many points of $C$, which can be avoided by local detours.
By moving one point at a time along paths missing the other marked
points, using cutoff vector fields in finitely many coordinate balls,
construct a smooth diffeomorphism $\Phi$ compactly supported in $O$
such that
\[
 \Phi(f(a))=s,\qquad \Phi(f(u))=b .
\]
We may adjust its derivatives at the two arrivals by postcomposition
with maps fixing the targets. In a small chart at each target
any positive-determinant linear map is obtainable in this way.
For a path $A_t$ from the identity to that map in
$\mathrm{GL}^+(m)$, cut off the field $\dot A_t A_t^{-1}x$ near
the origin and take its time-one map. This permits any desired
position of an unoriented tangent subspace of a given dimension.

Put $g=\Phi\circ f$. It agrees with $f$ near $B$ and $\Lambda$.
The incoming unstable germs at $a,u$ and the stable germs at $s,b$
are unchanged. Indeed the images of their defining backward and
forward tails are protected by $f(B)$ or $C$ in the required time
directions. Sufficiently far along each tail the local germ is
determined in an unchanged neighborhood of $Q_*$ or $\Lambda$,
and the remaining transport uses only finitely many unchanged germs.
The first intersection is at $s=g(a)$. The second is at $u$,
since $g(u)=b$ belongs to the stable disc of the fixed point $Q_*$.
At unstable index one, arrange the image of each unstable line
transverse to the appropriate stable hyperplane by the derivative
adjustments at $s,b$. Transversality at $b$ pulls back to $u$
by $Dg(u)^{-1}$, also when $x_u$ is not fixed.
For a periodic saddle these intersections persist for nearby maps
by hyperbolic continuation and transverse intersection of the
corresponding finite iterates of local discs. A periodic orbit
in the component of $D$ satisfies the access hypothesis because
removing finitely many points leaves that interior component
connected.
\end{proof}

For example, one can compose the model supported inside $D$ with a
diffeomorphism equal to the identity near $D$ carrying an exterior
horseshoe. To see the access condition explicitly, realize a second
copy of just the four affine $H_i$ in a disjoint interior ball
in the same component, by Section~\ref{sec:model}. At a constant
code, the stable plaque has fixed $x$ and the unstable plaque has
fixed $(y,z)$. The allowed $x$ coordinates form a Cantor set, as do
the first $z$ coordinates, by the separated contracting intervals
for the future and past codes. Arbitrarily close to the fixed point
on its stable plaque one may vary the first $z$ coordinate into a
gap, then leave the cube by varying $x$. On the unstable plaque
take $x$ in a gap and leave by varying the first $z$ coordinate.
These paths miss the whole horseshoe and can be continued to $D$.
The surgery preserves the horseshoe and all the original prescribed
branches, hence also any contacts constructed entirely on them.

The surgery need not be small on its support. The access condition
specifies where an exterior connection is possible while preserving
the exterior dynamics near $\Lambda$. If the exterior unstable
dimension is $k>1$, the dimension sum $1+(m-k)<m$ precludes a
transverse intersection in the first direction. This explains
the index restriction on the transverse assertion.

\end{document}